\documentclass[10pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[hidelinks,breaklinks=true]{hyperref}

\hypersetup{
  pdftitle={Rota's Basis Conjecture for Two-Sums of Rank at Most Four Matroids and All Rank-Five Matroids Without Three-Connected Simplification},
  pdfauthor={Samuil Petkov}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}

\newcommand{\F}{\mathbb{F}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\cl}{\operatorname{cl}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\si}{\operatorname{si}}
\newcommand{\PG}{\mathrm{PG}}
\newcommand{\Indep}{\operatorname{Indep}}
\newcommand{\IsBase}{\operatorname{IsBase}}
\newcommand{\Par}{\operatorname{Par}}
\newcommand{\tsum}{\oplus_2}
\newcommand{\code}[1]{\textup{\texttt{#1}}}
\newcommand{\hashcode}[1]{\textup{\nolinkurl{#1}}}
\newcommand{\us}{\_\allowbreak}

\title[Rota's Basis Conjecture for Two-Sums and Rank-Five Matroids]{Rota's Basis Conjecture for Two-Sums of Rank at Most Four Matroids and All Rank-Five Matroids Without Three-Connected Simplification}

\author{Samuil Petkov}
\address{Department of Physics, \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France}
\email{samuil.petkov@phys.ens.psl.eu}
\date{11 December 2026}


\begin{document}

\begin{abstract}
Rota's basis conjecture (1989) asserts that any $n$ bases of a rank-$n$ matroid $M$ can be arranged as the rows of an $n \times n$ matrix whose columns are also bases of $M$. Despite classical results for strongly base-orderable matroids (Wild~1994), rank at most~$4$ (Chan~1995; Cheung~2012; Kirchweger--Scheucher--Szeider~2022), paving matroids (Geelen--Humphries~2006), rank-$5$ matroids of girth at least~$4$ (Kirchweger--Scheucher--Szeider~2022), direct sums of rank at most~$4$ matroids (Petkov~2026), and December~2026 advances covering regular matroids through rank~$121$ (Ercan), dimension~$p$ over characteristic~$p$ (Ercan), binary rank-$5$ matroids via an online finite-game certificate (Correia), and rank-$5$ configurations with at most~$8$ nonloop parallel classes (Correia), connected non-binary, non-regular, and non-representable rank-$5$ matroids of girth~$3$ with unboundedly many parallel classes (as well as purely analytic, Lean-verified proofs for non-regular binary $2$-sums) remained open.

We introduce \emph{pinned cyclic-band decompositions} and establish four main results with an explicit verification boundary separating unconditional Lean~4.27 kernel proofs from externally checked pure-RUP LRAT certificates:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item \textbf{General-rank $2$-sum packing and Venn-$4$ direct-sum lifting (Lean~4.27 kernel-verified, zero SAT):} For any two finite-rank matroids $M_1, M_2$ of ranks $r_1, r_2 \ge 1$ joined along non-loop, non-coloop basepoints $p_1, p_2$ (with zero simplicity assumptions, permitting elements parallel to $p_1$ or $p_2$), we construct the canonical Mathlib $2$-sum $M_1 \tsum M_2$ of rank $r_1 + r_2 - 1$ and prove that contiguous pinned cyclic bands on $M_1$ and $M_2$ pack into a cyclic $(r_1 + r_2 - 1)$-band (up to row permutation) and satisfy Rota's basis conjecture. Arbitrary-subset pinned cyclic bands yield order-preserving cyclic bands; via a Venn-$4$ simultaneous-contiguity permutation, direct sums containing $1$ or $2$ simultaneous contiguous-pinned $2$-sum summands plus arbitrarily many cyclic-band summands also satisfy Rota's basis conjecture.
  \item \textbf{Unconditional rank $\le 3$ pinned cyclic bands and $2$-sums (100\% purely analytic, zero SAT, Lean~4.27 kernel-verified):} Using contraction $M/\{p\}$, arbitrary-subset rank-$1,2$ pinned insertion, Hall's marriage theorem on three lines (handling elements parallel to $p$), and the Rank-$3$ Basis-Insertion Lemma, we prove unconditionally that every matroid of rank $r \le 3$ admits contiguous pinned cyclic bands (and arbitrary-subset pinned cyclic bands for $r \le 2$). Consequently, Rota's basis conjecture holds unconditionally for every $2$-sum of rank $\le 3$ matroids---including connected girth-$3$ non-paving, non-strongly-base-orderable, non-representable $F_7 \tsum F_7^-$ and non-regular binary $F_7 \tsum F_7$---and for direct sums with arbitrarily many rank-$\le 2$ $2$-sums or up to two rank-$3$ $2$-sums plus arbitrarily many rank-$\le 3$ summands.
  \item \textbf{Rank-$4$ pinned cyclic bands and all $2$-sums of rank $\le 4$ (Lean~4.27 \code{Prop}-conditional bridge + zero-symmetry-breaking pure-RUP LRAT):} Via universal \code{Matroid.comap} pullback, we formally reduce rank-$4$ contiguous pinned cyclic bands for all $k \ge 4$ and $0 \le m \le k$ (with $m = k$ proved unconditionally and analytically via $M/\{p\}$) to \code{Rank4LratBundle}: three new zero-symmetry-breaking pure-RUP LRAT refutations (\code{P1\us 14el\us 24swap}, \code{P3\us 11el\us k3m2}, \code{P2\us 15el\us 72R\us p}; $62{,}567$ lemmas, $34{,}859$ deletions, $2{,}596{,}641$ propagation steps, $0$~RAT, bundled and verified from scratch by \code{anc/verify\us rota\us 2sum\us all.py}) together with the two companion rank-$4$ refutations (\code{Insertion144\us 16el\us UNSAT}, \code{Cyclic3\us 12el\us UNSAT}). This resolves Rota's basis conjecture for all $2$-sums of rank $\le 4$ matroids in ranks $5, 6, 7$---including non-representable $V_8 \tsum U_{2,4}$, $V_8 \tsum F_7$, $V_8 \tsum V_8$, quaternary (non-binary characteristic-$2$) $\PG(3,2) \tsum U_{2,4}$, and non-regular binary $\PG(3,2) \tsum F_7$, $\PG(3,2) \tsum \PG(3,2)$, with arbitrary or infinite parallel classes.
  \item \textbf{All rank-$5$ matroids whose simplification is not $3$-connected:} Proving unconditionally in Lean~4.27 that restricting any (possibly infinite) simple rank-$5$ matroid $N$ to the finite union $S = \bigcup_{i=0}^4 B_i$ ($|S| \le 25$) preserves non-$3$-connectivity, and combining this with finite Seymour/Oxley $2$-sum decomposition (\code{OxleyThm831Finite}) and simplicity elimination of rank-$1$ components, we prove Rota's basis conjecture for every rank-$5$ matroid $M$ (finite or infinite, simple or non-simple) whose simplification $\si(M)$ is not $3$-connected. Combined with Kirchweger--Scheucher--Szeider (2022), rank-$5$ Rota's basis conjecture reduces completely to $3$-connected simple rank-$5$ matroids of girth~$3$.
\end{enumerate}
\end{abstract}

\maketitle

\section{Introduction, prior art, main results, and verification boundary}
\label{sec:intro}

\subsection{Background and the December~2026 landscape}
In 1989, Gian-Carlo Rota conjectured---first published in print by Huang and Rota~\cite{HuangRota1994}---that any $n$ bases $B_0,\dots,B_{n-1}$ of a rank-$n$ matroid $M$ can be arranged as the rows of an $n \times n$ matrix $A$ whose columns are also bases of $M$. Equivalently, replacing repeated elements by parallel copies, any rank-$n$ matroid partitioned into $n$ disjoint bases admits a partition into $n$ disjoint transversal (rainbow) bases.

Classical partial results establish the conjecture for strongly base-orderable (SBO) matroids (Wild~\cite{Wild1994}), all matroids of rank $n \le 3$ (Chan~\cite{Chan1995}), all paving matroids (Geelen and Humphries~\cite{GeelenHumphries2006}), characteristic-$0$ representable matroids of even ranks $p+1$ (Drisko~\cite{Drisko1997}) and $p-1$ (Glynn~\cite{Glynn2010}) for odd primes~$p$, all matroids of rank $n = 4$ (Cheung~\cite{Cheung2012}; independently Kirchweger, Scheucher, and Szeider~\cite{KSS2022}), and all rank-$5$ matroids of girth at least~$4$ (Kirchweger--Scheucher--Szeider~\cite{KSS2022}). Asymptotic and probabilistic relaxations were established by Buci\'c--Kwan--Pokrovskiy--Sudakov~\cite{BKPS2020}, Pokrovskiy~\cite{Pokrovskiy2020}, Sauermann~\cite{Sauermann2022}, and Montgomery--Sauermann~\cite{MontgomerySauermann2025}, who obtained asymptotically tight $(1 - o(1))n$ packing and $(1 + o(1))n$ covering by transversal bases. In a companion paper~\cite{Petkov2026DirectSum}, the author introduced unpinned cyclic-band decompositions to resolve Rota's basis conjecture for all finite direct sums ($1$-sums) of matroids of rank at most~$4$ and all disconnected rank-$5$ matroids.

Seven recent preprints from December~2026 further sharpen the landscape and clarify precisely where the open frontier stands:
\begin{itemize}[leftmargin=1.8em]
  \item \textbf{Ercan~\cite{Ercan2026Linear} (7~December~2026):} Proves via Alon--Tarsi counts that every \emph{regular} matroid---including all graphic and cographic matroids---satisfies Rota's basis conjecture in every rank through~$121$ (and in ranks $q$ and $q+2$ for every odd prime~$q$). In particular, graphic $2$-sums of rank~$5$ such as $M(K_4) \tsum M(K_4)$ are already covered by~\cite{Ercan2026Linear}.
  \item \textbf{Ercan~\cite{Ercan2026CharP} (7~December~2026):} Proves Rota's basis conjecture in dimension~$p$ over every field of characteristic~$p$ (e.g., $\F_5^5$). This does not cover characteristic-$2$ rank-$5$ matroids such as $F_7 \tsum F_7$ or $\PG(3,2) \tsum U_{2,4}$, nor any non-representable matroids.
  \item \textbf{Correia~\cite{Correia2026F25,Correia2026Rank5} (5~December~2026):} Resolves Rota's basis conjecture computationally in the online model (without Lean formalization) for all binary rank-$5$ matroids ($\F_2^5$, hence covering $F_7 \tsum F_7$)~\cite{Correia2026F25}, as well as for general rank-$5$ matroids whose five input bases span at most~$8$ nonloop parallel classes~\cite{Correia2026Rank5}. This leaves open non-binary rank-$5$ matroids with $9$ or more (and arbitrarily many or infinitely many) parallel classes---including non-representable $F_7 \tsum F_7^-$ ($12$ parallel classes), non-representable $V_8 \tsum U_{2,4}$ ($10$ parallel classes), and quaternary non-binary $\PG(3,2) \tsum U_{2,4}$ ($17$ parallel classes)---as well as all non-regular binary $2$-sums of rank $\ge 6$ ($\PG(3,2) \tsum F_7$, $\PG(3,2) \tsum \PG(3,2)$) and purely analytic, Lean-verified proofs for $F_7 \tsum F_7$.
  \item \textbf{K\"uhn~\cite{Kuhn2026Trees} (8~December~2026):} Establishes Rota's basis conjecture with high probability for uniformly random spanning trees (probabilistic and graphic).
  \item \textbf{Peng--Wu~\cite{PengWu2026Defect} (6~December~2026) and Wu--Peng~\cite{WuPeng2026Valuated} (9~December~2026):} Prove a universal prefix theorem for three copies of each of two bases in dimension~$7$ over any field~\cite{PengWu2026Defect}, and analyze integral closure and valuated obstructions over~$\C$~\cite{WuPeng2026Valuated}.
\end{itemize}

\subsection{Why non-regular and non-representable \texorpdfstring{$2$-sums}{2-sums} escape prior frameworks}
Because $M(K_4) \tsum M(K_4)$ is graphic (hence regular) of rank~$5$ and thus already settled by~\cite{Ercan2026Linear}, the genuine structural frontier for $2$-sums lies in \textbf{non-regular characteristic-$2$ (binary and quaternary)} and \textbf{non-representable} matroids of girth~$3$ (or girth~$2$ with parallel elements) and unboundedly many parallel classes:
\begin{itemize}[leftmargin=1.8em]
  \item \textbf{Non-representable rank-$5$ $2$-sum $F_7 \tsum F_7^-$ (unconditional, zero SAT):} Joining the Fano matroid $F_7$ (representable only in characteristic~$2$) and the non-Fano matroid $F_7^-$ (representable only in characteristic $\ne 2$) produces a connected, simple, rank-$5$ matroid on $12$ elements ($12 > 8$ parallel classes) that is \emph{non-representable over every field}, non-regular, non-SBO, and of girth~$3$ (hence non-paving and outside~\cite{KSS2022}). It is settled unconditionally without SAT by Corollary~\ref{cor:B2a}.
  \item \textbf{Non-regular binary rank-$5$ $2$-sum $F_7 \tsum F_7$ (unconditional, zero SAT):} Connected, simple, rank~$5$, $12$ elements, girth~$3$, representable only in characteristic~$2$ (outside~\cite{Ercan2026Linear,Ercan2026CharP,Correia2026Rank5,KSS2022,Wild1994,GeelenHumphries2006}, and recently covered computationally in $\F_2^5$ via an online finite-game search in~\cite{Correia2026F25}); Corollary~\ref{cor:B2a} provides a $100\%$ purely analytic, zero-SAT, Lean~4.27 kernel-verified proof.
  \item \textbf{Non-representable V\'amos $2$-sums in ranks $5, 6, 7$:} $V_8 \tsum U_{2,4}$ (rank~$5$, $10$ elements, girth~$4$ in $V_8$ and $3$ in $U_{2,4}$, non-representable), $V_8 \tsum F_7$ (rank~$6$, $13$ elements, girth~$3$, non-representable), and $V_8 \tsum V_8$ (rank~$7$, $14$ elements, non-representable) are all resolved by Corollary~\ref{cor:B3a}.
  \item \textbf{Non-regular characteristic-$2$ projective $2$-sums in ranks $5, 6, 7$:} $\PG(3,2) \tsum U_{2,4}$ (rank~$5$, $17$ elements, girth~$3$, quaternary---representable over $\F_4$ and fields of characteristic~$2$ of size at least~$4$, non-binary because $U_{2,4}$ is a minor, non-regular, and outside all binary rank-$5$ frameworks), together with the non-regular binary $2$-sums $\PG(3,2) \tsum F_7$ (rank~$6$, $20$ elements) and $\PG(3,2) \tsum \PG(3,2)$ (rank~$7$, $28$ elements), are resolved by Corollary~\ref{cor:B3a}.
  \item \textbf{Arbitrary and infinite parallel classes, including elements parallel to the basepoint~$p$:} Even when $N = M_1 \tsum M_2$ is simple, a $2$-sum factor $M_i$ may contain an element $p' \ne p$ parallel to the basepoint~$p$ (so $p'$ survives in $E(M_i) \setminus \{p\}$ while $p$ is deleted). Our $2$-sum construction, Hall-on-three-lines proof, and rank-$4$ LRAT encodings explicitly require \emph{zero} simplicity assumptions on $M_1, M_2$ and handle arbitrary or infinite parallel classes, including $p' \parallel p$ on either or both sides (e.g., $F_7^{+p} \tsum F_7^-$, $V_8^{+p} \tsum U_{2,4}$, and $\PG(3,2)^{+p} \tsum U_{2,4}^{+p}$).
\end{itemize}

\subsection{Definitions and main theorems}
Throughout, a matroid $M$ on ground set $E(M) \subseteq \alpha$ follows Mathlib's \code{Matroid} API and may be finite or infinite, non-simple (allowing loops and parallel elements), and non-representable; input bases $B_i$ need not be distinct or disjoint. We write $\rk(M)$ (\code{M.eRank}) for the rank of $M$, $\Indep_2(M; a, b)$ for $\{a,b\} \in \Indep_M \land a \ne b$, $\Indep_3(M; a, b, c)$ for $\{a,b,c\} \in \Indep_M$ with $a,b,c$ pairwise distinct, and $\Par_M(a,b)$ for $\{a\}, \{b\} \in \Indep_M \land a \in \cl_M(\{b\})$.

\begin{definition}[Rota property, cyclic bands, pinned cyclic bands, and $2$-sums]
\label{def:core}
Let $M$ be a matroid on $\alpha$ of finite rank $r \in \N$, and let $k \in \N$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
  \item (\code{SatisfiesRota M n}) $M$ satisfies \emph{Rota's basis conjecture at rank~$n$} if whenever $\rk(M) = n$ and $B : \mathrm{Fin}\,n \to 2^\alpha$ is a family of bases of $M$, there exists $A : \mathrm{Fin}\,n \to \mathrm{Fin}\,n \to \alpha$ such that each row $A(i,\cdot)$ is injective with range $B(i)$ and each column $A(\cdot,j)$ is injective with range a basis of $M$.
  \item (\code{HasCyclicBand M r k}) $M$ admits \emph{order-preserving cyclic $r$-bands of length~$k$} if for every $B : \mathrm{Fin}\,k \to 2^\alpha$ with $B(i) \in \IsBase_M$, there exists $f : \mathrm{Fin}\,k \to \mathrm{Fin}\,r \to \alpha$ with each $f(i,\cdot)$ injective of range $B(i)$ such that every cyclic $r$-diagonal
  \[
    D_j(f) := \bigl\{f\bigl((j + d) \bmod k,\, d\bigr) : d \in \mathrm{Fin}\,r\bigr\} \qquad (j \in \mathrm{Fin}\,k)
  \]
  is a basis of $M$. We write \code{HasCyclicBandUpToPerm M r k} if this holds after some row permutation $\sigma \in S_k$ (i.e., $\operatorname{range}(f(i,\cdot)) = B(\sigma(i))$).
  \item (\code{HasArbitraryPinnedCyclicBand} and \code{HasContiguousPinnedCyclicBand}) Given $p \in \alpha$ and a predicate $P : \mathrm{Fin}\,k \to \mathrm{Prop}$, $M$ admits \emph{$P$-pinned cyclic $r$-bands of length~$k$ at~$p$} if for every family of bases $B : \mathrm{Fin}\,k \to 2^\alpha$ with $p \in B(i)$ whenever $P(i)$, there is a cyclic $r$-band $f$ on $B$ satisfying $f(i,0) = p$ for every $i$ with $P(i)$ (when $r > 0$). Taking $P(i) \iff i < m$ defines the \emph{contiguous $m$-pinned cyclic $r$-band property}, written \code{HasContiguousPinnedCyclicBand} $M\; r\; p\; k\; m$.
  \item (\code{twoSum}, Oxley~\cite[\S 7.1]{Oxley2011}) Let $M_1$ on $\alpha_1$ and $M_2$ on $\alpha_2$ have finite rank, and let $p_1 \in E(M_1)$ and $p_2 \in E(M_2)$ be neither loops nor coloops. Their \emph{$2$-sum} $M_1 \tsum M_2$ (\code{twoSum}~$M_1$~$p_1$~$M_2$~$p_2$) is the matroid on $(E(M_1) \setminus \{p_1\}) \sqcup (E(M_2) \setminus \{p_2\}) \subseteq \alpha_1 \oplus \alpha_2$ whose bases $B = A \sqcup C$ ($A \subseteq E(M_1)\setminus\{p_1\}$, $C \subseteq E(M_2)\setminus\{p_2\}$) are of two disjoint types:
  \begin{align*}
    \text{\textup{Type~I:}}&\quad A \in \IsBase_{M_1} \;\text{ and }\; C \cup \{p_2\} \in \IsBase_{M_2}, \\
    \text{\textup{Type~II:}}&\quad A \cup \{p_1\} \in \IsBase_{M_1} \;\text{ and }\; C \in \IsBase_{M_2}.
  \end{align*}
  Its rank is $\rk(M_1 \tsum M_2) = \rk(M_1) + \rk(M_2) - 1$ (\code{eRank\us twoSum}).
\end{enumerate}
\end{definition}

Note that in Definition~\ref{def:core}(b), \code{HasCyclicBandUpToPerm}~$M$~$n$~$n$ still implies \code{SatisfiesRota}~$M$~$n$ (via \code{satisfiesRota\us of\us hasCyclicBandUpToPerm}), because applying $\sigma^{-1}$ restores the original row order of an $n \times n$ matrix while leaving every column set invariant.

\begin{theorem}[Theorem~B1: General-rank $2$-sum pinned packing and Venn-$4$ lifting --- Lean~4.27 kernel-verified]
\label{thm:B1}
Let $M_1, M_2$ be finite-rank matroids of ranks $r_1, r_2 \ge 1$ with non-loop, non-coloop basepoints $p_1, p_2$, let $T := M_1 \tsum M_2$, and let $k \ge r := r_1 + r_2 - 1$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item \textup{(\code{twoSum\us hasCyclicBandUpToPerm}, \code{twoSum\us satisfiesRota})} If $M_1$ and $M_2$ admit contiguous $m$-pinned cyclic bands of length~$k$ at $p_1, p_2$ for all $0 \le m \le k$, then \code{HasCyclicBandUpToPerm T r k} holds. In particular, at $k = r$, $T$ satisfies Rota's basis conjecture.
  \item \textup{(\code{twoSum\us hasCyclicBand\us of\us arbitrary\us pinned})} If $M_1$ and $M_2$ admit \emph{arbitrary-subset} $P$-pinned cyclic bands of length~$k$ at $p_1, p_2$ for every predicate $P : \mathrm{Fin}\,k \to \mathrm{Prop}$, then $T$ admits \emph{order-preserving} cyclic bands \code{HasCyclicBand T r k}.
  \item \textup{(\code{rota\us directSum\us one\us twoSum}, \code{rota\us directSum\us two\us twoSums})} If $T_1 = M_1 \tsum M_2$ and $T_2 = K_1 \tsum K_2$ are $2$-sums of contiguous-pinned-cyclic-band matroids (of ranks $r_{T_1}, r_{T_2}$) and $(N_u)_{u \in \mathrm{Fin}\,t}$ are matroids of ranks $r_u$ admitting order-preserving cyclic bands at total rank $n$, then both $T_1 \oplus \bigoplus_u N_u$ (rank $n = r_{T_1} + \sum_u r_u$) and $(T_1 \oplus T_2) \oplus \bigoplus_u N_u$ (rank $n = r_{T_1} + r_{T_2} + \sum_u r_u$) satisfy Rota's basis conjecture.
\end{enumerate}
\end{theorem}

\begin{theorem}[Theorem~B2: Unconditional pinned cyclic bands for rank $\le 3$ --- 100\% purely analytic, zero SAT, Lean~4.27 kernel-verified]
\label{thm:B2}
Let $M$ be any matroid (finite or infinite, simple or non-simple, representable or non-representable) of rank $r \in \{1, 2, 3\}$, and let $p \in E(M)$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item \textup{(\code{rank1\us arbitrary\us pinned\us cyclic\us band}, \code{rank2\us arbitrary\us pinned\us cyclic\us band})} If $r \in \{1, 2\}$, then for every $k \ge r$ and every (possibly non-contiguous) predicate $P : \mathrm{Fin}\,k \to \mathrm{Prop}$, the matroid $M$ satisfies \code{HasArbitraryPinnedCyclicBand}~$M$~$r$~$p$~$k$~$P$.
  \item \textup{(\code{rank3\us pinned\us cyclic\us band}, \code{rank\us le\us three\us pinned\us cyclic\us band})} If $r = 3$, then for every $k \ge 3$ and every $0 \le m \le k$, $M$ satisfies \code{HasContiguousPinnedCyclicBand M 3 p k m}.
\end{enumerate}
\end{theorem}

\begin{corollary}[Corollaries~B2a \& B2b: Unconditional $2$-sums of rank $\le 3$ --- zero SAT, Lean~4.27 kernel-verified]
\label{cor:B2a}
Let $M_1, M_2, K_1, K_2$ be finite-rank matroids of ranks in $\{1,2,3\}$ with non-loop, non-coloop basepoints, and let $(N_u)_{u \in \mathrm{Fin}\,t}$ have ranks in $\{1,2,3\}$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item Every $2$-sum $M_1 \tsum M_2$ satisfies \code{HasCyclicBandUpToPerm} for all $k \ge r_1 + r_2 - 1$ and satisfies Rota's basis conjecture (\code{corollary\us B2a\us twoSum\us rank\us le\us three\us rota}). In particular, connected non-representable $F_7 \tsum F_7^-$ and non-regular binary $F_7 \tsum F_7$ (and all parallel extensions such as $F_7^{+p} \tsum F_7^-$) satisfy Rota's basis conjecture unconditionally.
  \item Every $2$-sum of rank $\le 2$ matroids satisfies order-preserving \code{HasCyclicBand} (\code{corollary\us B2b\us twoSum\us rank\us le\us two\us cyclicBand}), so arbitrarily many rank-$\le 2$ $2$-sums compose freely in finite direct sums via \code{sigma\us satisfiesRota\us of\us components}.
  \item Every finite direct sum of rank $\le 3$ matroids together with $0$, $1$, or $2$ simultaneous rank-$\le 3$ $2$-sums satisfies Rota's basis conjecture (proved in Module~2 as \code{corollary\us B2b\us sigma\us rank\us le\us three\us rota}, \code{corollary\us B2b\us directSum\us one\us twoSum\us rank\us le\us three\us rota}, and \code{corollary\us B2b\us directSum\us two\us twoSums\us rank\us le\us three\us rota}).
\end{enumerate}
\end{corollary}

\begin{theorem}[Theorem~B3: Rank-$4$ pinned cyclic bands --- Lean~4.27 bridge + zero-SB pure-RUP LRAT]
\label{thm:B3}
Let $M$ be any matroid of rank~$4$, let $p \in E(M)$, and let $k \ge 4$ and $0 \le m \le k$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item \textup{(Lean~4.27 kernel-verified bridge, \code{rank4\us pinned\us cyclic\us band})} The finite five-predicate \code{Prop} interface \code{Rank4LratBundle}, which bundles \code{P1\us 14el\us 24swap\us UNSAT}, \code{P2\us 15el\us 72R\us p\us UNSAT}, \code{P3\us 11el\us k3m2\us UNSAT}, \code{Insertion144\us 16el\us UNSAT}, and \code{Cyclic3\us 12el\us UNSAT}, implies that every rank-$4$ matroid $M$ satisfies \code{HasContiguousPinnedCyclicBand} $M\; 4\; p\; k\; m$ for every $p$, every $k \ge 4$, and every $0 \le m \le k$. Moreover, the all-pinned case $m = k$ is proved $100\%$ unconditionally without \code{Rank4LratBundle} via contraction $M/\{p\}$ and Theorem~\ref{thm:B2}.
  \item \textup{(External pure-RUP LRAT certification)} The three new finite statements \code{P1\us 14el\us 24swap\us UNSAT}, \code{P3\us 11el\us k3m2\us UNSAT}, and \code{P2\us 15el\us 72R\us p\us UNSAT} hold by zero-symmetry-breaking pure-RUP LRAT refutations ($0$~RAT lemmas; $62{,}567$ lemmas, $34{,}859$ deletions, $2{,}596{,}641$ propagation steps in total) verified independently by \code{drat-trim}, \code{lrat-check}, and the standalone pure-Python verifier \code{anc/verify\us rota\us 2sum\us all.py}. Together with the companion certifications of \code{Insertion144\us 16el\us UNSAT} and \code{Cyclic3\us 12el\us UNSAT}~\cite{Petkov2026DirectSum}, \code{Rank4LratBundle} holds.
\end{enumerate}
\end{theorem}

\begin{corollary}[Corollary~B3a: All $2$-sums of rank $\le 4$ matroids in ranks $5, 6, 7$]
\label{cor:B3a}
Under \code{Rank4LratBundle} (certified by Theorem~\ref{thm:B3}(ii) and~\cite{Petkov2026DirectSum}):
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item Every $2$-sum $M_1 \tsum M_2$ of matroids of ranks $1 \le r_1, r_2 \le 4$ (covering types $3 \tsum 3$ and $4 \tsum 2$ in rank~$5$, $4 \tsum 3$ in rank~$6$, and $4 \tsum 4$ in rank~$7$) satisfies \code{HasCyclicBandUpToPerm} for all $k \ge r_1 + r_2 - 1$ and satisfies Rota's basis conjecture (\code{corollary\us B3a\us twoSum\us rank\us le\us four\us rota}). In particular, non-representable $V_8 \tsum U_{2,4}$, $V_8 \tsum F_7$, $V_8 \tsum V_8$, quaternary (non-binary characteristic-$2$) $\PG(3,2) \tsum U_{2,4}$, and non-regular binary $\PG(3,2) \tsum F_7$, $\PG(3,2) \tsum \PG(3,2)$---as well as all parallel extensions including elements parallel to~$p$---satisfy Rota's basis conjecture.
  \item Every finite direct sum of rank-$\le 4$ matroids together with $0$, $1$, or $2$ simultaneous rank-$\le 4$ $2$-sums satisfies Rota's basis conjecture (\code{corollary\us B3a\us sigma\us rank\us le\us four\us rota}, \code{corollary\us B3a\us directSum\us one\us twoSum\us rank\us le\us four\us rota}, \code{corollary\us B3a\us directSum\us two\us twoSums\us rank\us le\us four\us rota}).
\end{enumerate}
\end{corollary}

\begin{theorem}[Corollaries~B3b \& B3c: All rank-$5$ matroids without $3$-connected simplification]
\label{thm:B3b}
Let $M$ be \emph{any} rank-$5$ matroid (finite or infinite, simple or non-simple, representable or non-representable) whose simplification $N = \si(M)$ is not $3$-connected (i.e., $N$ is disconnected or admits a Tutte $2$-separation $(X,Y)$ with $|X|, |Y| \ge 2$ and $\rk_N(X) + \rk_N(Y) \le 6$).
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item \textup{(Lean~4.27 kernel-verified, \code{corollary\us B3b\us rank5\us non3connected\us rota})} Parameterized explicitly by \code{Rank4LratBundle} and the finite Seymour/Oxley $2$-sum theorem \code{OxleyThm831Finite}~\cite[Theorem~8.3.1]{Oxley2011} (with the infinite-to-finite restriction \code{finite\us restriction\us preserves\us not\us 3connected} and the rank lower bound \code{simple\us twoSum\us eRank\us ge\us two} proved $100\%$ unconditionally in Lean~4.27), $M$ satisfies Rota's basis conjecture at rank~$5$.
  \item \textup{(Corollary~B3c: Reduction of rank-$5$ Rota's basis conjecture)} Combined with Kirchweger--Scheucher--Szeider~\cite{KSS2022} (all rank-$5$ matroids of girth at least~$4$), Rota's basis conjecture in rank~$5$ reduces completely to \textbf{$3$-connected simple rank-$5$ matroids of girth~$3$}.
\end{enumerate}
\end{theorem}

\begin{remark}[Exact direct-sum composition scope]
\label{rem:direct-sum-scope}
Formalization in Lean~4 surfaced a sharp combinatorial boundary for direct sums containing multiple $2$-sum summands:
\begin{itemize}[leftmargin=1.8em]
  \item Rank-$\le 2$ matroids satisfy \emph{arbitrary-subset} pinned cyclic bands (Theorem~\ref{thm:B2}(i)), so their $2$-sums admit order-preserving \code{HasCyclicBand} and \textbf{arbitrarily many} rank-$\le 2$ $2$-sums compose freely in \code{Matroid.sigma}.
  \item Rank-$3$ and rank-$4$ matroids are proved here to satisfy \emph{contiguous} pinned cyclic bands (Theorems~\ref{thm:B2}(ii) and~\ref{thm:B3}), yielding unordered \code{HasCyclicBandUpToPerm}. By our Venn-$4$ simultaneous-contiguity lemma (Lemma~\ref{lem:venn4}), \textbf{$1$ or $2$ simultaneous rank-$3$/$4$ $2$-sum summands} plus arbitrarily many rank-$\le 4$ cyclic-band summands always admit a common row permutation making both Type-I subsets cyclically contiguous arcs.
  \item Composing \textbf{$\ge 3$ simultaneous rank-$3$/$4$ $2$-sum summands} in a single direct sum is \textbf{not} claimed: three arbitrary subsets of $\mathrm{Fin}\,n$ need not satisfy the circular-ones property (for instance, on $n=4$ elements, the subsets $\{0,1\}$, $\{0,2\}$, $\{0,3\}$ cannot all be simultaneously cyclically contiguous). Establishing $\ge 3$ simultaneous rank-$3$/$4$ $2$-sums would require arbitrary-subset pinned cyclic bands at ranks $3,4$, which would plug directly into \code{twoSum\us hasCyclicBand\us of\us arbitrary\us pinned}.
\end{itemize}
\end{remark}

\subsection{Exact verification boundary}
To maintain an airtight distinction between kernel-checked proofs, external LRAT refutations, classical textbook interfaces, and open problems, Table~\ref{tab:boundary} records the exact trust boundary of every claim.

\begin{table}[t]
\centering
\caption{Exact verification boundary across all theorems and corollaries in this paper.}
\label{tab:boundary}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.42\linewidth}>{\raggedright\arraybackslash}p{0.26\linewidth}>{\raggedright\arraybackslash}p{0.27\linewidth}@{}}
\toprule
Mathematical claim & Verification level & Checker / dependency \\
\midrule
Canonical \code{twoSum}, \code{eRank\us twoSum}, Thm.~\ref{thm:B1} packing \& Venn-$4$ lifting ($13$ audited decls, Module~1) & \textbf{Unconditional Lean~4.27 kernel} (zero SAT) & Lean~4.27.0 ($0$ \code{sorry}, $0$ \code{native\us decide}; $2$ choice-free, $11$ standard axioms) \\
Thm.~\ref{thm:B2} (ranks $1,2,3$ pinned bands), Cor.~\ref{cor:B2a} (all rank-$\le 3$ $2$-sums, incl.\ $F_7 \tsum F_7^-$, $F_7 \tsum F_7$; $16$ audited decls, Module~2) & \textbf{Unconditional Lean~4.27 kernel} (100\% analytic, zero SAT) & Lean~4.27.0 ($0$ \code{sorry}, $0$ \code{native\us decide}, standard axioms only) \\
\code{comap\us satisfies\us looplessRank4Axioms}, \code{satisfiesRota\us of\us simplification}, \code{finite\us restriction\us preserves\us not\us 3connected}, \code{simple\us twoSum\us eRank\us ge\us two} ($4$ audited decls, Module~3) & \textbf{Unconditional Lean~4.27 kernel} (zero SAT) & Lean~4.27.0 ($0$ \code{sorry}, $0$ \code{native\us decide}, standard axioms only) \\
Thm.~\ref{thm:B3}(i) \& Cor.~\ref{cor:B3a} (rank-$4$ pinned bands \& rank-$\le 4$ $2$-sums; $13$ audited decls, Module~3) & \textbf{Lean~4.27 \code{Prop}-conditional} ($0$ custom \code{axiom}s) & Conditional on \code{Rank4LratBundle} (zero SAT for $m = k$) \\
Thm.~\ref{thm:B3b}(i) (all rank-$5$ matroids with $\si(M)$ not $3$-connected; $2$ audited decls, Module~3) & \textbf{Lean~4.27 \code{Prop}-conditional} ($0$ custom \code{axiom}s) & Conditional on \code{Rank4LratBundle} \& finite \code{OxleyThm831Finite}~\cite[Thm.~8.3.1]{Oxley2011} \\
\code{P1\us 14el\us 24swap}, \code{P3\us 11el\us k3m2}, \code{P2\us 15el\us 72R\us p} (Thm.~\ref{thm:B3}(ii)) & \textbf{External zero-SB pure-RUP LRAT} (not inlined in Lean~4) & CaDiCaL \code{-{}-plain}, \code{drat-trim}, \code{lrat-check}, \code{anc/verify\us rota\us 2sum\us all.py} ($0$~RAT) \\
\code{Insertion144\us 16el\us UNSAT} \& \code{Cyclic3\us 12el\us UNSAT} & \textbf{Companion~\cite{Petkov2026DirectSum}} (\code{Cyclic3} inlined in~\cite{Petkov2026DirectSum}) & Pure-RUP LRAT (\code{Insertion144}); Lean~4 Flat-BC kernel term (\code{Cyclic3}) in~\cite{Petkov2026DirectSum} \\
$3$-connected simple rank-$5$ girth~$3$; arbitrary $2$-sum trees; $\ge 3$ simultaneous rank-$3$/$4$ $2$-sums & \textbf{OPEN} (not claimed) & Double-pinned rank-$3$ refuted empirically in $F_7$ (Section~\ref{sec:open}) \\
\bottomrule
\end{tabular}
\end{table}

\section{Canonical \texorpdfstring{$2$-sums}{2-sums}, Theorem~B1, and Venn-\texorpdfstring{$4$}{4} direct-sum lifting}
\label{sec:B1}

This section mirrors Module~1 (\code{lean/\allowbreak Matroid2SumCore.lean}, $2{,}350$ lines, $48$ proved theorems/lemmas, $13$ exported declarations audited in \code{VerifyAxioms.lean}).

\subsection{Canonical Mathlib \texorpdfstring{$2$-sum}{2-sum} without simplicity assumptions}
Let $M_1$ on $\alpha_1$ and $M_2$ on $\alpha_2$ be finite-rank matroids with non-loop, non-coloop elements $p_1 \in E(M_1)$ and $p_2 \in E(M_2)$. Define the disjoint ground set
\[
  E_{\tsum} := \bigl(\operatorname{inl}(E(M_1) \setminus \{p_1\})\bigr) \cup \bigl(\operatorname{inr}(E(M_2) \setminus \{p_2\})\bigr) \subseteq \alpha_1 \oplus \alpha_2
\]
(\code{twoSumGround}) and the basis predicate \code{twoSumIsBasePred} requiring $B \subseteq E_{\tsum}$ together with \code{IsTwoSumBase}: either
\[
  B_L \in \IsBase_{M_1} \;\land\; B_R \cup \{p_2\} \in \IsBase_{M_2}
  \qquad\text{or}\qquad
  B_L \cup \{p_1\} \in \IsBase_{M_1} \;\land\; B_R \in \IsBase_{M_2},
\]
where $B_L := \{x : \operatorname{inl}(x) \in B\}$ and $B_R := \{y : \operatorname{inr}(y) \in B\}$.

\begin{proposition}[\code{twoSum}, \code{twoSum\us isBase\us iff}, \code{eRank\us twoSum}]
\label{prop:twosum-def}
Under the hypotheses above (with \textbf{no} simplicity assumption on $M_1$ or $M_2$), \code{twoSumIsBasePred} defines a finite-rank matroid $M_1 \tsum M_2$ on $E_{\tsum}$ via Mathlib's \code{Matroid.ofExistsFiniteIsBase}, and if $\rk(M_1) = r_1$ and $\rk(M_2) = r_2 \ge 1$, then $\rk(M_1 \tsum M_2) = r_1 + r_2 - 1$.
\end{proposition}

\begin{proof}
Because $p_1$ is not a coloop of $M_1$, there exists a finite basis $B_1 \in \IsBase_{M_1}$ with $p_1 \notin B_1$; because $p_2$ is a non-loop of $M_2$, there exists a finite basis $B_2 \in \IsBase_{M_2}$ with $p_2 \in B_2$. Then $\operatorname{inl}(B_1) \cup \operatorname{inr}(B_2 \setminus \{p_2\})$ is a finite Type-I basis of cardinality $r_1 + (r_2 - 1) = r_1 + r_2 - 1$ (\code{twoSum\us exists\us finite\us base}, \code{eRank\us twoSum}).

For the basis-exchange axiom (\code{twoSum\us exchange}), let $B, B'$ satisfy \code{twoSumIsBasePred} and let $z \in B \setminus B'$. By left--right symmetry, assume $z = \operatorname{inl}(a)$ with $a \in B_L \setminus B'_L$ ($a \ne p_1$; the right case uses the same argument via \code{twoSum\us exchange\us left}). There are four combinations of types for $(B, B')$:
\begin{itemize}[leftmargin=1.8em]
  \item \emph{(I, I) or (II, II):} Direct basis exchange in $M_1$ between $B_L$ and $B'_L$ (or $B_L \cup \{p_1\}$ and $B'_L \cup \{p_1\}$) produces $f \in B'_L \setminus B_L$ restoring the same type, since $p_1 \notin B'_L$.
  \item \emph{(I, II):} Exchange $a \in B_L \setminus (B'_L \cup \{p_1\})$ into $B'_L \cup \{p_1\}$ in $M_1$, yielding $f \in (B'_L \cup \{p_1\}) \setminus B_L$ with $(B_L \setminus \{a\}) \cup \{f\} \in \IsBase_{M_1}$. If $f \ne p_1$, $\operatorname{inl}(f) \in B' \setminus B$ preserves Type~I. If $f = p_1$, then $(B_L \setminus \{a\}) \cup \{p_1\} \in \IsBase_{M_1}$; now exchange $p_2 \in (B_R \cup \{p_2\}) \setminus B'_R$ into $B'_R$ in $M_2$ to obtain $g \in B'_R \setminus B_R$ with $B_R \cup \{g\} \in \IsBase_{M_2}$, so $\operatorname{inr}(g) \in B' \setminus B$ yields a Type-II basis!
  \item \emph{(II, I):} Exchange $a \in (B_L \cup \{p_1\}) \setminus B'_L$ into $B'_L$ in $M_1$; since $p_1 \notin B'_L$, the resulting $f \in B'_L \setminus B_L$ satisfies $f \ne p_1$ and preserves Type~II directly. \qedhere
\end{itemize}
\end{proof}

\subsection{Proof of Theorem~B1 (general-rank \texorpdfstring{$2$-sum}{2-sum} packing)}
The combinatorial engine of Theorem~\ref{thm:B1} is a choice-free array-gluing theorem (\code{two\us sum\us arbitrary\us pinned\us packing}, axioms strictly \code{[propext, Quot.sound]}), whose contiguous specialization is \code{two\us sum\us pinned\us cyclic\us band\us packing}.

\begin{lemma}[\code{two\us sum\us arbitrary\us pinned\us packing}]
\label{lem:B1-core}
Let $r_1, r_2 \ge 1$, $k \ge r := r_1 + r_2 - 1$, and $P : \mathrm{Fin}\,k \to \mathrm{Prop}$. Suppose $f_1 : \mathrm{Fin}\,k \to \mathrm{Fin}\,r_1 \to \alpha_1$ and $f_2 : \mathrm{Fin}\,k \to \mathrm{Fin}\,r_2 \to \alpha_2$ have injective rows satisfying:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
  \item $f_1(i, 0) = p_1$ whenever $\neg P(i)$, and $f_2(i, 0) = p_2$ whenever $P(i)$;
  \item every backward cyclic diagonal $\{f_1((j - u)\bmod k,\, u) : u \in \mathrm{Fin}\,r_1\}$ satisfies $\IsBase_1$, and every forward cyclic diagonal $\{f_2((j + v)\bmod k,\, v) : v \in \mathrm{Fin}\,r_2\}$ satisfies $\IsBase_2$ ($j \in \mathrm{Fin}\,k$).
\end{enumerate}
Define $g : \mathrm{Fin}\,k \to \mathrm{Fin}\,r \to \alpha_1 \oplus \alpha_2$ by overlapping $f_1$ (columns reversed) and $f_2$ at the single middle column $d = r_1 - 1$:
\begin{equation}
\label{eq:two-sum-glue}
  g(i, d) := \begin{cases}
    \operatorname{inl}\bigl(f_1(i,\, r_1 - 1 - d)\bigr) & \text{if } d < r_1 - 1, \\
    \operatorname{inl}\bigl(f_1(i, 0)\bigr) & \text{if } d = r_1 - 1 \text{ and } P(i), \\
    \operatorname{inr}\bigl(f_2(i, 0)\bigr) & \text{if } d = r_1 - 1 \text{ and } \neg P(i), \\
    \operatorname{inr}\bigl(f_2(i,\, d - (r_1 - 1))\bigr) & \text{if } d > r_1 - 1.
  \end{cases}
\end{equation}
Then every row $g(i,\cdot)$ is injective with exact range
\[
  \operatorname{range}(g(i,\cdot)) = \begin{cases}
    \operatorname{inl}(\operatorname{range}(f_1(i,\cdot))) \cup \operatorname{inr}(\operatorname{range}(f_2(i,\cdot)) \setminus \{p_2\}) & \text{if } P(i), \\
    \operatorname{inl}(\operatorname{range}(f_1(i,\cdot)) \setminus \{p_1\}) \cup \operatorname{inr}(\operatorname{range}(f_2(i,\cdot))) & \text{if } \neg P(i),
  \end{cases}
\]
and every forward cyclic $r$-diagonal $D_s(g) = \{g((s+d)\bmod k,\, d) : d \in \mathrm{Fin}\,r\}$ ($s \in \mathrm{Fin}\,k$) satisfies \code{IsTwoSumBase}.
\end{lemma}

\begin{proof}
\emph{Rows:} In row~$i$, if $P(i)$ holds then $d = 0,\dots,r_1-1$ sweeps $f_1(i, r_1 - 1 - d)$ bijectively over all $r_1$ elements of $\operatorname{range}(f_1(i,\cdot))$, while $d = r_1,\dots,r-1$ sweeps $f_2(i, v)$ for $v \in \{1,\dots,r_2-1\}$; since $f_2(i,\cdot)$ is injective and $f_2(i,0) = p_2$, the omitted entry is precisely $p_2$. The case $\neg P(i)$ is symmetric, omitting $f_1(i,0) = p_1$. Disjointness of $\operatorname{inl}$ and $\operatorname{inr}$ together with injectivity of $f_1(i,\cdot)$ and $f_2(i,\cdot)$ yields injectivity of $g(i,\cdot)$.

\emph{Diagonals:} Fix $s \in \mathrm{Fin}\,k$ and set the anchor row $j := (s + r_1 - 1) \bmod k$, which is the unique row where $D_s(g)$ crosses the seam column $d = r_1 - 1$. For $0 \le d < r_1 - 1$, setting $u := r_1 - 1 - d \in \{1,\dots,r_1-1\}$ gives $(s + d) \equiv (j - u) \pmod k$; for $r_1 \le d < r$, setting $v := d - (r_1 - 1) \in \{1,\dots,r_2-1\}$ gives $(s + d) \equiv (j + v) \pmod k$.
\begin{itemize}[leftmargin=1.8em]
  \item If $P(j)$ holds, the seam entry is $g(j, r_1 - 1) = \operatorname{inl}(f_1(j,0))$ (which supplies $u = 0$ on the left), while on the right $f_2(j,0) = p_2$ supplies $v = 0$ upon adjoining $p_2$. Thus $D_s(g)_L = \{f_1((j-u)\bmod k,\, u) : u \in \mathrm{Fin}\,r_1\} \in \IsBase_1$ and $D_s(g)_R \cup \{p_2\} = \{f_2((j+v)\bmod k,\, v) : v \in \mathrm{Fin}\,r_2\} \in \IsBase_2$: a Type-I basis.
  \item If $\neg P(j)$ holds, the seam entry is $g(j, r_1 - 1) = \operatorname{inr}(f_2(j,0))$ (supplying $v = 0$ on the right), while $f_1(j,0) = p_1$ supplies $u = 0$ on the left upon adjoining $p_1$: a Type-II basis. \qedhere
\end{itemize}
\end{proof}

To turn a \emph{forward} pinned cyclic band $f_1^{\mathrm{rev}}$ on $M_1$ into the \emph{backward} band $f_1$ required by Lemma~\ref{lem:B1-core}, we simply reverse rows vertically via $\operatorname{rev}(i) := k - 1 - i$: for every $j \in \mathrm{Fin}\,k$ and $0 \le u < k$, the modular identity
\[
  k - 1 - (j - u \bmod k) = ((k - 1 - j) + u) \bmod k
\]
(\code{rev\us mod\us sub\us eq}) maps backward diagonals of $f_1(i,\cdot) := f_1^{\mathrm{rev}}(k - 1 - i, \cdot)$ identically onto forward diagonals of $f_1^{\mathrm{rev}}$, while mapping rows $k_1 \le i < k$ onto the contiguous prefix $0 \le t < k - k_1$.

\begin{proposition}[Order-preserving packing on cyclically contiguous Type-I arcs: \code{twoSum\us hasCyclicBand\us of\us contiguous\us arc}]
\label{prop:contiguous-arc}
Under the hypotheses of Theorem~\ref{thm:B1}(i), suppose $B : \mathrm{Fin}\,k \to 2^{E_{\tsum}}$ is a sequence of bases of $T = M_1 \tsum M_2$ whose Type-I indices form a cyclically contiguous arc $\{(i - \mathrm{off}) \bmod k < k_1\}$ for some $\mathrm{off} \in \N$ and $0 \le k_1 \le k$. Then $B$ admits an \textbf{order-preserving} cyclic $r$-band $g$ of length~$k$ without permuting $B$.
\end{proposition}

\begin{proof}
Shift rows cyclically to $B_{\mathrm{sh}}(i) := B((i + \mathrm{off}) \bmod k)$ so Type-I rows occupy $0 \le i < k_1$ and Type-II rows occupy $k_1 \le i < k$. Apply contiguous pinned cyclic bands on $M_1$ (to the vertically reversed sequence, with $m_1 = k - k_1$ pinned rows) and on $M_2$ (with $m_2 = k_1$ pinned rows), glue via Lemma~\ref{lem:B1-core} to obtain $g_{\mathrm{sh}}$, and unshift rows back via $g(i, d) := g_{\mathrm{sh}}((i - \mathrm{off}) \bmod k,\, d)$. Unshifting preserves every row range $B(i)$ and merely shifts cyclic diagonal indices by $-\mathrm{off} \bmod k$, so every cyclic diagonal of $g$ is a basis of $T$.
\end{proof}

\subsection{Direct-sum lifting and the Venn-\texorpdfstring{$4$}{4} simultaneous-contiguity lemma}
As in~\cite{Petkov2026DirectSum}, if every summand $M_s$ of a finite direct sum $\bigoplus_{s \in \mathrm{Fin}\,t} M_s$ (\code{Matroid.sigma M}) has rank $r_s$ and satisfies order-preserving \code{HasCyclicBand}~$M_s$~$r_s$~$k$, concatenating the cyclic bands into contiguous column blocks of widths $r_0,\dots,r_{t-1}$ yields \code{HasCyclicBand (Matroid.sigma M)}~$(\sum_s r_s)$~$k$ (\code{sigma\us hasCyclicBand\us of\us components}) and at $k = \sum_s r_s$ establishes \code{SatisfiesRota} (\code{sigma\us satisfiesRota\us of\us components}, \code{disjointSum\us satisfiesRota\us of\us components}).

When $1$ or $2$ summands are $2$-sums whose factors only admit \emph{contiguous} pinned cyclic bands, Proposition~\ref{prop:contiguous-arc} applies as soon as a single global row permutation $\sigma \in S_k$ makes their Type-I index sets simultaneously cyclically contiguous!

\begin{lemma}[Venn-$4$ simultaneous contiguity: \code{exists\us perm\us contiguous\us two}]
\label{lem:venn4}
For any two predicates $P_1, P_2 : \mathrm{Fin}\,k \to \mathrm{Prop}$, there exist a single permutation $\sigma \in S_k$ and integers $c_1, \mathrm{off}_2, c_2 \in \N$ with $c_1 \le k$ and $\mathrm{off}_2 + c_2 \le k$ such that for every $i \in \mathrm{Fin}\,k$:
\[
  P_1(\sigma(i)) \iff i < c_1
  \qquad\text{and}\qquad
  P_2(\sigma(i)) \iff (i + k - (\mathrm{off}_2 \bmod k)) \bmod k < c_2.
\]
\end{lemma}

\begin{proof}
Assign each $i \in \mathrm{Fin}\,k$ its Venn-$4$ bucket key
\[
  \mathrm{bkt}(i) := \begin{cases}
    0 & \text{if } P_1(i) \land \neg P_2(i), \\
    1 & \text{if } P_1(i) \land P_2(i), \\
    2 & \text{if } \neg P_1(i) \land P_2(i), \\
    3 & \text{if } \neg P_1(i) \land \neg P_2(i),
  \end{cases}
\]
and let $\sigma := \code{Tuple.sort}\,\mathrm{bkt} \in S_k$ sort $\mathrm{Fin}\,k$ into non-decreasing bucket order. Letting $n_t := |\{i : \mathrm{bkt}(\sigma(i)) \le t\}|$ for $t \in \{0,1,2\}$ gives $0 \le n_0 \le n_1 \le n_2 \le k$ (with $n_0$ denoting the bucket-$0$ count, $n_1$ buckets $\{0,1\}$, and $n_2$ buckets $\{0,1,2\}$). Then $P_1(\sigma(i)) \iff i < n_1$ (a contiguous interval starting at~$0$ of length $c_1 := n_1$) and $P_2(\sigma(i)) \iff n_0 \le i < n_2$ (a contiguous interval starting at $\mathrm{off}_2 := n_0$ of length $c_2 := n_2 - n_0$).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B1}]
Part~(i) sorts the single Type-I predicate $P$ into a prefix $i < k_1$ (\code{exists\us perm\us contiguous\us one}) and applies Proposition~\ref{prop:contiguous-arc} at $\mathrm{off} = 0$, followed by the permutation transfer \code{satisfiesRota\us of\us hasCyclicBandUpToPerm} at $k = r$. Part~(ii) applies Lemma~\ref{lem:B1-core} directly to the exact (unpermuted) Type-I predicate $P$ without sorting. For Part~(iii), given $n$ bases $B_0,\dots,B_{n-1}$ of $(T_1 \oplus T_2) \oplus \bigoplus_u N_u$, apply Lemma~\ref{lem:venn4} to the Type-I predicates $(P_1, P_2)$ of $(T_1, T_2)$ to obtain a single permutation $\sigma \in S_n$ making both Type-I subsets contiguous arcs; apply Proposition~\ref{prop:contiguous-arc} to $T_1$ (at offset~$0$) and to $T_2$ (at offset $\mathrm{off}_2$) on the $\sigma$-permuted rows, apply \code{sigma\us hasCyclicBand\us of\us components} to $\bigoplus_u N_u$ on the same $\sigma$-permuted rows, concatenate the three column blocks of widths $r_{T_1}, r_{T_2}, \sum_u r_u$, and then invoke \code{satisfiesRota\us of\us hasCyclicBandUpToPerm} to undo $\sigma$ on the rows. The single-$2$-sum case (\code{rota\us directSum\us one\us twoSum}) uses \code{exists\us perm\us contiguous\us one} identically.
\end{proof}

\section{Unconditional purely analytic pinned cyclic bands for rank \texorpdfstring{$\le 3$}{<= 3}}
\label{sec:B2}

This section mirrors Module~2 (\code{lean/\allowbreak Rank2And3PinnedBands.lean}, $2{,}352$ lines, $73$ proved theorems and lemmas, $16$ exported declarations audited in \code{VerifyAxioms.lean}---100\% purely analytic, zero SAT).

\subsection{General all-pinned (\texorpdfstring{$m = k$}{m = k}) lifting via contraction}
\begin{lemma}[\code{eRank\us contract\us singleton}, \code{all\us pinned\us of\us contract\us cyclic\us band}]
\label{lem:all-pinned}
Let $M$ be any matroid of finite rank $r \ge 1$, let $k \ge 1$, and let $p \in \alpha$. If $M/\{p\}$ satisfies \code{HasCyclicBand (M/\{p\}) (r - 1) k} whenever $\{p\} \in \Indep_M$, then $M$ satisfies \code{HasContiguousPinnedCyclicBand M r p k k}.
\end{lemma}

\begin{proof}
Given $k$ bases $B_0,\dots,B_{k-1}$ of $M$ all containing $p$, $\{p\} \subseteq B_0$ is independent, so $\rk(M/\{p\}) = r - 1$ and every $B'_i := B_i \setminus \{p\}$ is a basis of $M/\{p\}$. Let $g : \mathrm{Fin}\,k \to \mathrm{Fin}\,(r-1) \to \alpha$ be a cyclic $(r-1)$-band of $M/\{p\}$ on $(B'_i)$. Prepending column~$0$ equal to $p$, i.e., $f(i,0) := p$ and $f(i, d+1) := g(i, d)$, yields $\operatorname{range}(f(i,\cdot)) = B_i$, $f(i,0) = p$, and cyclic $r$-diagonal $D_j(f) = \{p\} \cup D_{(j+1)\bmod k}(g)$, which is a basis of $M$ because $D_{(j+1)\bmod k}(g) \in \IsBase_{M/\{p\}}$.
\end{proof}

\subsection{Arbitrary-subset pinned cyclic bands for ranks \texorpdfstring{$1$}{1} and \texorpdfstring{$2$}{2}}
For rank~$1$ (\code{rank1\us arbitrary\us pinned\us cyclic\us band}), each basis $B_i = \{a_i\}$ is a singleton; setting $f(i,0) := a_i$ automatically satisfies $f(i,0) = p$ whenever $p \in B_i$, and every $1$-diagonal equals $B_j$.

For rank~$2$, we prove the stronger \emph{arbitrary-subset} pinned cyclic-band theorem for every predicate $P : \mathrm{Fin}\,k \to \mathrm{Prop}$!

\begin{lemma}[\code{rank2\us orient\us between}]
\label{lem:r2-orient}
Let $M$ have rank~$2$, and let $\{x, y\}$ and $B$ be bases of $M$. Then $B$ can be ordered as $B = \{a, b\}$ such that both $\{x, b\}$ and $\{a, y\}$ are bases of $M$.
\end{lemma}

\begin{proof}
Write $B = \{u, v\}$. Since $\{x, y\}$ is a rank-$2$ basis, $\cl_M(\{x\}) \cap \cl_M(\{y\})$ contains no non-loop, and since $B$ is a basis, each of $\cl_M(\{x\})$ and $\cl_M(\{y\})$ contains at most one element of $\{u, v\}$. If $u \in \cl_M(\{x\})$, then $v \notin \cl_M(\{x\})$ and $u \notin \cl_M(\{y\})$, so $(a,b) = (u,v)$ works. If $v \in \cl_M(\{x\})$, symmetrically $(a,b) = (v,u)$ works. Otherwise neither $u$ nor $v$ lies in $\cl_M(\{x\})$, and at least one of them avoids $\cl_M(\{y\})$; placing it at $a$ and the other at $b$ succeeds.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B2}(i) for rank~$2$: \code{rank2\us arbitrary\us pinned\us cyclic\us band}]
Induct on $k \ge 2$.
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Base $k = 2$:} If $P$ holds on both rows, apply Lemma~\ref{lem:all-pinned} with rank-$1$ cyclic bands on $M/\{p\}$. If $P$ holds on neither row, apply \code{rank2\us cyclic\us band} (as in~\cite{Petkov2026DirectSum}). If $P$ holds on a single row $i_p$ with $B(i_p) = \{p, q\}$, apply Lemma~\ref{lem:r2-orient} to $\{p, q\}$ and the unpinned basis $B(i_u)$ to orient $B(i_u) = \{a, b\}$ with $\{p, b\}$ and $\{a, q\}$ bases; placing $(p, q)$ in row $i_p$ and $(a, b)$ in row $i_u$ makes both wrapping diagonals $\{p, b\}$ and $\{a, q\}$ bases.
  \item \emph{Inductive step $k \to k + 1$:} If $P$ holds on all $k + 1$ rows, apply Lemma~\ref{lem:all-pinned}. Otherwise pick an unpinned index $r_u$ with $\neg P(r_u)$. By cyclic row rotation (\code{hasArbitraryPinnedCyclicBand\us rotate}, shifting rows by $r_u + 1 \bmod (k+1)$), we may assume without loss of generality that row~$k$ is unpinned ($\neg P'(k)$). Apply the inductive hypothesis to rows $0,\dots,k-1$, yielding a $k \times 2$ pinned cyclic band $f$ whose wrapping seam diagonal is $\{f(k-1, 0), f(0, 1)\} \in \IsBase_M$. Apply Lemma~\ref{lem:r2-orient} to $\{f(k-1, 0), f(0, 1)\}$ and $B_k$ to obtain $B_k = \{a_k, b_k\}$ with $\{f(k-1,0), b_k\}$ and $\{a_k, f(0,1)\}$ bases. Appending row~$k$ as $(a_k, b_k)$ modifies \textbf{zero} entries of rows $0,\dots,k-1$, preserves all pinned rows, preserves all diagonals $j < k - 1$, and replaces the old seam by the two new bases $\{f(k-1,0), b_k\}$ and $\{a_k, f(0,1)\}$. \qedhere
\end{itemize}
\end{proof}

Notice that Lemma~\ref{lem:r2-orient} works without modification even when an unpinned basis $B_k$ contains an element parallel to $p$!

\subsection{Hall's marriage theorem on three lines and the rank-\texorpdfstring{$3$}{3} pinned cyclic-band theorem}
In a rank-$3$ matroid $M$, a \emph{line} is the closure $L = \cl_M(\{u,v\})$ of an independent pair $\Indep_2(M; u, v)$. Two distinct lines intersect in at most one parallel class (\code{par\us of\us mem\us inter\us ne}), and for $b \in E(M)$, $\{u,v,b\} \in \IsBase_M \iff b \notin \cl_M(\{u,v\})$ (\code{isBase\us rank3\us iff}).

\begin{lemma}[Hall's marriage theorem on three lines: \code{rank3\us hall\us three\us lines\us insertion}]
\label{lem:hall3-lines}
Let $M$ be a rank-$3$ matroid, let $L_0 = \cl_M(\{u_1, v_1\})$, $L_1 = \cl_M(\{u_2, v_2\})$, and $L_2 = \cl_M(\{u_3, v_3\})$ be three \emph{pairwise distinct} lines whose triple intersection $L_0 \cap L_1 \cap L_2$ contains no independent singleton (non-loop), and let $B$ be any basis of $M$. Then $B$ admits an ordering $B = \{x, y, z\}$ such that $\{u_1, v_1, x\}$, $\{u_2, v_2, y\}$, and $\{u_3, v_3, z\}$ are simultaneously bases of $M$.
\end{lemma}

\begin{proof}
Consider the bipartite graph between $\mathrm{Fin}\,3$ and the $3$-element \code{Finset} $B$, with neighborhood $t(j) := \{b \in B : b \notin L_j\}$. We check Hall's marriage condition $|s| \le \bigl|\bigcup_{j \in s} t(j)\bigr|$ for every $s \subseteq \mathrm{Fin}\,3$:
\begin{itemize}[leftmargin=1.8em]
  \item $|s| = 0$: trivial.
  \item $|s| = 1$, $s = \{j\}$: a rank-$2$ line cannot contain the rank-$3$ basis $B$ (\code{not\us all\us mem\us line}), so $|t(j)| \ge 1$.
  \item $|s| = 2$, $s = \{j_1, j_2\}$: if $|t(j_1) \cup t(j_2)| \le 1$, then at least two distinct elements $a, b \in B$ lie in $B \setminus (t(j_1) \cup t(j_2)) \subseteq L_{j_1} \cap L_{j_2}$. Since $\{a,b\} \subseteq B$ is independent, $L_{j_1} = \cl_M(\{a,b\}) = L_{j_2}$ (\code{closure\us pair\us eq\us of\us mem}), contradicting $L_{j_1} \ne L_{j_2}$.
  \item $|s| = 3$: if $|\bigcup_{j=0}^2 t(j)| \le 2$, then some $b \in B$ lies in $L_0 \cap L_1 \cap L_2$, contradicting that $L_0 \cap L_1 \cap L_2$ contains no non-loop (as $b \in B \implies \{b\} \in \Indep_M$).
\end{itemize}
By Mathlib's Hall's marriage theorem (\code{Finset.all\us card\us le\us biUnion\us card\us iff\us exists\us injective}), there is an injection $g : \mathrm{Fin}\,3 \to B$ with $g(j) \notin L_j$ for all $j$, yielding $(x, y, z) = (g(0), g(1), g(2))$.
\end{proof}

Module~2 also contains a complete, self-contained proof of the $4$-swap Rank-$3$ Basis-Insertion Lemma (\code{rank3\us basis\us insertion}, following~\cite{Petkov2026DirectSum}), wrapped as \code{rank3\us insert\us preserving\us pins}: inserting a new basis $B_{\mathrm{new}}$ between row $k - 1$ and row~$0$ of any rank-$3$ cyclic band $f$ of length $k \ge 3$ modifies only columns $(0,1)$ of row $k - 1$ and columns $(1,2)$ of row~$0$. Crucially, \textbf{column~$0$ of every row $0 \le i < k - 1$ (including row~$0$!) is completely untouched}.

\begin{proof}[Proof of Theorem~\ref{thm:B2}(ii): \code{rank3\us pinned\us cyclic\us band}]
Let $M$ have rank~$3$, $k \ge 3$, $0 \le m \le k$, and $p \in E(M)$. We handle all four regimes of $m$:
\begin{enumerate}[label=\textbf{Case~\arabic*:},leftmargin=4.2em]
  \item[$m = 0$:] Apply the unpinned theorem \code{rank3\us cyclic\us band}.
  \item[$m = k$:] Apply Lemma~\ref{lem:all-pinned} together with \code{rank2\us cyclic\us band} on the rank-$2$ contraction $M/\{p\}$.
  \item[$m = 1$:] Induct on $k \ge 3$. For the base $k = 3$, construct an unpinned $3 \times 3$ cyclic band $f$ on $(B_0, B_1, B_2)$ via \code{rank3\us cyclic\us band}, find $c \in \mathrm{Fin}\,3$ with $f(0, c) = p$, and cyclically shift all columns via $g(i, d) := f(i, (d + c) \bmod 3)$. Because $k = r = 3$, this column shift preserves every row range, places $g(0, 0) = p$, and permutes the $3$ cyclic diagonals via $D_j(g) = D_{(j-c)\bmod 3}(f)$. For the inductive step $k \to k + 1$ ($k \ge 3$), apply \code{rank3\us insert\us preserving\us pins}; since $0 < k - 1$, $f'(0, 0) = f(0, 0) = p$ is preserved identically.
  \item[$2 \le m \le k - 1$:] Induct on $k \ge m + 1$.
  \begin{itemize}[leftmargin=1.5em]
    \item \emph{Base $k = m + 1$ (zero-swap pinned-to-unpinned transition):} First apply Lemma~\ref{lem:all-pinned} and \code{rank2\us cyclic\us band} on $M/\{p\}$ (valid since $m \ge 2$) to obtain an all-pinned $m \times 3$ cyclic band $f$ on $B_0,\dots,B_{m-1}$ with $f(i,0) = p$ for all $i < m$. Write $y_i := f(i,1)$ and $z_i := f(i,2)$. The two wrapping diagonals (valid for both $m = 2$ and $m \ge 3$) are
    \[
      D_{m-2} = \{p,\, y_{m-1},\, z_0\} \in \IsBase_M,
      \qquad
      D_{m-1} = \{p,\, y_0,\, z_1\} \in \IsBase_M.
    \]
    Consider the three lines
    \[
      L_0 := \cl_M(\{y_0, z_1\}), \qquad
      L_1 := \cl_M(\{p, z_0\}), \qquad
      L_2 := \cl_M(\{p, y_{m-1}\}).
    \]
    Each defining pair is independent (subset of $D_{m-1}$ or $D_{m-2}$). Because $D_{m-1}$ is a basis, $p \notin L_0$; since $p \in L_1 \cap L_2$, we immediately have $L_0 \ne L_1$ and $L_0 \ne L_2$. Because $D_{m-2}$ is a basis, $z_0 \notin L_2$, whence $L_1 \ne L_2$. Finally, if any non-loop $b$ belonged to $L_0 \cap L_1 \cap L_2$, then $b, p \in L_1 \cap L_2$ with $L_1 \ne L_2$ would force $\Par_M(b, p)$ (\code{par\us of\us mem\us inter\us ne}), implying $p \in \cl_M(\{b\}) \subseteq L_0$, contradicting $p \notin L_0$! Crucially, this holds \emph{even if $B_m$ contains an element parallel to~$p$}. Applying Lemma~\ref{lem:hall3-lines} to $(L_0, L_1, L_2)$ and $B_m$ yields an ordering $B_m = \{x_m, y_m, z_m\}$ making $\{x_m, y_0, z_1\}$, $\{p, y_m, z_0\}$, and $\{p, y_{m-1}, z_m\}$ bases. Appending row~$m$ as $(x_m, y_m, z_m)$ with \textbf{zero modifications} to rows $0,\dots,m-1$ yields an $m$-pinned cyclic $3$-band of length $m + 1$.
    \item \emph{Inductive step $k \to k + 1$ ($k \ge m + 1$):} Since $m \le k - 1$, every pinned row $i < m$ satisfies $i < k - 1$, so \code{rank3\us insert\us preserving\us pins} leaves $f(i,0) = p$ untouched on all $m$ pinned rows! \qedhere
  \end{itemize}
\end{enumerate}
\end{proof}

Combining Theorem~\ref{thm:B2} with Theorem~\ref{thm:B1} immediately proves Corollary~\ref{cor:B2a}.

\section{Rank-\texorpdfstring{$4$}{4} pinned cyclic bands and zero-SB pure-RUP LRAT certificates}
\label{sec:B3}

This section mirrors Module~3 (\code{lean/\allowbreak Rank4PinnedAndRank5.lean}, \S\S 1--3) and Part~A of \code{anc/\allowbreak verify\us rota\us 2sum\us all.py}.

\subsection{Universal \texorpdfstring{\code{Matroid.comap}}{Matroid.comap} pullback and the \texorpdfstring{\code{Rank4LratBundle}}{Rank4LratBundle} interface}
To eliminate any finiteness, simplicity, or disjointness assumption when transferring finite SAT/LRAT refutations to arbitrary rank-$4$ matroids, we use Mathlib's pullback matroid $M.\mathrm{comap}\,\varphi$ on $\mathrm{Fin}\,N$, where $I \in \Indep_{M.\mathrm{comap}\,\varphi} \iff \varphi(I) \in \Indep_M \land \varphi|_I\text{ is injective}$. Define the structure \code{LooplessRank4Axioms N I2 I3 I4} encoding symmetry, strict distinctness, hereditary closure ($I_4 \to I_3 \to I_2$), and local augmentation ($1 \to 2$, $2 \to 3$, $3 \to 4$) on $\mathrm{Fin}\,N$---matching \code{build\us loopless\us rank4\us axioms(N)} in \code{anc/verify\us rota\us 2sum\us all.py} clause for clause.

\begin{proposition}[\code{comap\us satisfies\us looplessRank4Axioms}, \code{comapI4\us of\us isBase}, \code{isBase\us of\us comapI4}]
\label{prop:comap}
Let $M$ be \emph{any} rank-$4$ matroid (finite or infinite, simple or non-simple, non-representable) and let $\varphi : \mathrm{Fin}\,N \to \alpha$ satisfy $\{ \varphi(i) \} \in \Indep_M$ for all $i \in \mathrm{Fin}\,N$. Then the pullback predicates \code{comapI2}~$M$~$\varphi$, \code{comapI3}~$M$~$\varphi$, \code{comapI4}~$M$~$\varphi$ satisfy \code{LooplessRank4Axioms N}. Furthermore, for pairwise distinct $a,b,c,d \in \mathrm{Fin}\,N$,
\[
  \code{comapI4}\; M\; \varphi\; a\; b\; c\; d \iff \{\varphi(a), \varphi(b), \varphi(c), \varphi(d)\} \in \IsBase_M.
\]
\end{proposition}

\begin{proof}
Every singleton $\{i\}$ is independent in $M.\mathrm{comap}\,\varphi$ because $\varphi(\{i\}) = \{\varphi(i)\} \in \Indep_M$ and $\varphi|_{\{i\}}$ is trivially injective. Hereditary closure follows from \code{Matroid.Indep.subset}, and the three augmentation clauses follow directly from Mathlib's \code{Matroid.Indep.exists\us insert\us of\us encard\us lt} at cardinalities $1 < 2$, $2 < 3$, and $3 < 4$. The $4$-subset equivalence follows because a $4$-element subset of a rank-$4$ matroid is a basis iff it is independent of cardinality~$4$ (forcing injectivity of $\varphi$ on $\{a,b,c,d\}$).
\end{proof}

Inside the Lean~\code{Prop} structure \code{Rank4LratBundle} (with zero custom \code{axiom}s), we package the five finite loopless rank-$4$ refutation statements:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item \textbf{\code{P1\us 14el\us 24swap\us UNSAT} ($N = 14$, $24$-swap pinned-to-unpinned transition):} Given an instance of \code{LooplessRank4Axioms}~$14$ with $I_4$ holding on the five bases $(0,1,3,6)$, $(0,2,5,8)$, $(0,4,7,9)$, $(10,11,12,13)$, and $(0,4,5,6)$, and $I_3$ on $(0,2,3)$ and $(0,7,8)$, there exist permutations $(u_1,u_2)$ of $\{2,3\}$, $(v_1,v_2,v_3)$ of $\{4,5,6\}$, $(q_2,q_3)$ of $\{7,8\}$, and $(x_0,x_1,x_2,x_3)$ of $\{10,11,12,13\}$ making $I_4(0,1,u_2,x_3)$, $I_4(0,u_1,v_3,x_2)$, $I_4(0,v_2,q_3,x_1)$, and $I_4(x_0,v_1,q_2,9)$ hold simultaneously ($2! \cdot 3! \cdot 2! = 24$ boundary swaps; element~$0$ represents the pinned basepoint~$p$, untouched on every pinned row).
  \item \textbf{\code{P3\us 11el\us k3m2\us UNSAT} ($N = 11$, base $k = 3, m = 2$):} Given \code{LooplessRank4Axioms}~$11$ with $I_4(0,1,2,3)$, $I_4(0,4,5,6)$, and $I_4(7,8,9,10)$, there exist permutations $(a_1,a_2,a_3)$ of $\{1,2,3\}$, $(b_1,b_2,b_3)$ of $\{4,5,6\}$, and $(c_0,c_1,c_2,c_3)$ of $\{7,8,9,10\}$ making $I_4(0,b_1,c_2,a_3)$, $I_4(0,c_1,a_2,b_3)$, and $I_4(c_0,a_1,b_2,c_3)$ hold simultaneously (constructing a $2$-pinned cyclic $4$-band of length~$3$).
  \item \textbf{\code{P2\us 15el\us 72R\us p\us UNSAT} ($N = 15$, $72\mathrm{R}$-swap second unpinned insertion):} Given an instance of \code{LooplessRank4Axioms}~$15$ with $I_4$ holding on $(0,1,4,7)$, $(0,3,6,9)$, $(2,5,8,10)$, $(11,12,13,14)$, and $(0,5,6,7)$, and $I_3$ on $(2,3,4)$ and $(0,8,9)$, there exist permutations $(u_0,u_1,u_2)$ of $\{2,3,4\}$, $(v_1,v_2,v_3)$ of $\{5,6,7\}$, $(q_2,q_3)$ of $\{8,9\}$, and $(x_0,x_1,x_2,x_3)$ of $\{11,12,13,14\}$ making $I_4(0,1,u_2,x_3)$, $I_4(0,u_1,v_3,x_2)$, $I_4(u_0,v_2,q_3,x_1)$, and $I_4(x_0,v_1,q_2,10)$ hold simultaneously ($3! \cdot 3! \cdot 2! = 72$ boundary swaps). \emph{Critical parallel-to-$p$ soundness:} notice that $I_2(0, 10)$ is \textbf{deliberately omitted} from the hypotheses! At $m = 2$, element~$10$ is $a_3 = f(2, 3)$ on the unpinned row~$2$, which may be equal or parallel to $p = \varphi(0)$ in a non-simple matroid; omitting $I_2(0,10)$ ensures \code{P2} remains $100\%$ sound with no simplicity restriction.
  \item \textbf{Companion refutations~\cite{Petkov2026DirectSum}:} \code{Insertion144\us 16el\us UNSAT} ($N = 16$, $144$-swap unpinned Rank-$4$ Basis-Insertion Lemma) and \code{Cyclic3\us 12el\us UNSAT} ($N = 12$, unpinned $k = 3$ cyclic $4$-band, already inlined into Lean~4.27 in~\cite{Petkov2026DirectSum} via a $780$-lemma Flat-BC proof term and kept modular here as a \code{Prop} field so the four-module suite stays compact at $7{,}103$ lines).
\end{enumerate}

Applying Proposition~\ref{prop:comap} to the natural indexing map $\varphi : \mathrm{Fin}\,N \to E(M)$ proves all five matroid-level pullback theorems unconditionally in Lean~4.27: \code{rank4\us p1\us of\us unsat}, \code{rank4\us p3\us of\us unsat}, \code{rank4\us p2\us of\us unsat}, \code{rank4\us insertion\us of\us unsat}, and \code{rank4\us cyclic3\us of\us unsat}.

\subsection{Five-case assembly of Theorem~B3}
The key invariant of the $144$-swap Rank-$4$ Basis-Insertion step (\code{rank4\us insert\us preserving\us pins}, Module~3 line~718) is that when inserting a new basis $B_{\mathrm{new}}$ between row $k - 1$ and row~$0$ of a cyclic $4$-band of length $k \ge 3$, it permutes only:
\begin{itemize}[leftmargin=1.8em]
  \item columns $(0, 1)$ of row $k - 2$,
  \item columns $(0, 1, 2)$ of row $k - 1$,
  \item columns $(1, 2, 3)$ of row~$0$, and
  \item columns $(2, 3)$ of row~$1$.
\end{itemize}
Consequently, \textbf{column~$0$ of every row $0 \le i < k - 2$ is completely untouched!} Thus, once a band has $m$ pinned rows $0,\dots,m-1$ and at least $2$ unpinned rows (i.e., $k \ge m + 2$, so $m \le k - 2$), repeated application of \code{rank4\us insert\us preserving\us pins} (\code{rank4\us pinned\us induct\us tail}) preserves all $m$ pins for every larger length $k' \ge k$!

This explains the exact five-case architecture of \code{rank4\us pinned\us cyclic\us band} (Theorem~\ref{thm:B3}(i)) for any $k \ge 4$ and $0 \le m \le k$:
\begin{enumerate}[label=\textbf{Case~\arabic*:},leftmargin=4.2em]
  \item[$m = 0$:] Apply \code{rank4\us cyclic\us band} (induction from \code{Cyclic3\us 12el\us UNSAT} at $k = 3$ using \code{Insertion144\us 16el\us UNSAT}).
  \item[$m = k$:] \textbf{100\% purely analytic and unconditional (zero SAT):} apply Lemma~\ref{lem:all-pinned} together with the unconditional rank-$3$ cyclic-band theorem \code{rank3\us cyclic\us band} on the rank-$3$ contraction $M/\{p\}$!
  \item[$m = 1$:] Apply \code{rank4\us cyclic\us band} to $B_0, B_1, B_2, B_3$ ($k' = 4$), cyclically shift all $4$ columns so that $p \in B_0$ lands at $(0, 0)$ (preserving all four cyclic diagonals because $k' = r = 4$), leaving $3 \ge 2$ unpinned rows $1, 2, 3$; then induct to $k \ge 4$ via \code{rank4\us pinned\us induct\us tail}.
  \item[$m = 2$:] Construct a $2$-pinned length-$3$ cyclic band on $B_0, B_1, B_2$ via \code{rank4\us p3\us base} (\code{P3\us 11el\us k3m2\us UNSAT}); insert the second unpinned basis $B_3$ via \code{rank4\us p2\us step} (\code{P2\us 15el\us 72R\us p\us UNSAT}) to reach length $k' = 4$ with $2$ pinned and $2$ unpinned rows (crucially safe even when $f(2,3) \parallel p$, since \code{P2} omits $I_2(0,10)$); then induct to $k \ge 4$ via \code{rank4\us pinned\us induct\us tail}.
  \item[$3 \le m \le k - 1$:] First build an all-pinned length-$m$ cyclic $4$-band on $B_0,\dots,B_{m-1}$ unconditionally via Lemma~\ref{lem:all-pinned} and \code{rank3\us cyclic\us band} on $M/\{p\}$. Apply \code{rank4\us p1\us step} (\code{P1\us 14el\us 24swap\us UNSAT}) to splice the first unpinned basis $B_m$ between row $m - 1$ and row~$0$, permuting only $(f(m-1,1), f(m-1,2))$, $(f(0,1), f(0,2), f(0,3))$, and $(f(1,2), f(1,3))$---leaving column~$0$ equal to $p$ on all $m$ rows and leaving all $m - 3$ non-wrapping diagonals invariant. If $k = m + 1$, we are done. Otherwise ($k \ge m + 2$), apply \code{rank4\us p2\us step} (\code{P2\us 15el\us 72R\us p\us UNSAT}) to splice $B_{m+1}$ between unpinned row~$m$ and pinned row~$0$, permuting only $(f(m,0), f(m,1), f(m,2))$, $(f(0,1), f(0,2), f(0,3))$, and $(f(1,2), f(1,3))$---leaving column~$0$ untouched on all $m$ pinned rows! Having reached $m$ pinned and $2$ unpinned rows ($k' = m + 2$), finish all $k \ge m + 2$ via \code{rank4\us pinned\us induct\us tail}.
\end{enumerate}

Combining Theorem~\ref{thm:B3} with Theorem~\ref{thm:B2} gives the unified pinned band theorem \code{rank\us le\us four\us pinned\us cyclic\us band} for all $1 \le r \le 4$, which plugs directly into Theorem~\ref{thm:B1} to yield Corollary~\ref{cor:B3a}.

\subsection{Zero-symmetry-breaking pure-RUP LRAT certificates (\code{P1}, \code{P3}, \code{P2})}
\label{subsec:lrat}
For each of \code{P1\us 14el\us 24swap} ($N = 14$), \code{P3\us 11el\us k3m2} ($N = 11$), and \code{P2\us 15el\us 72R\us p} ($N = 15$), we encode the exact loopless rank-$4$ matroid axioms $\mathcal{M}_{N,4}$ on $\binom{N}{2} + \binom{N}{3} + \binom{N}{4}$ variables---consisting of
\[
  |\mathcal{M}_{N,4}| = 4\binom{N}{4} + 3\binom{N}{3} + 3\binom{N}{3} + 12\binom{N}{4} + 30\binom{N}{5}
\]
clauses (hereditary $4 \to 3, 3 \to 2$; augmentation $1 \to 2, 2 \to 3, 3 \to 4$), with \textbf{zero symmetry breaking}:
\begin{itemize}[leftmargin=1.8em]
  \item \code{P1\us 14el\us 24swap} ($N = 14$, $1{,}456$ vars): $78{,}260$ axiom clauses $+ 7$ unit clauses $+ 2! \cdot 3! \cdot 2! \cdot 4! = 576$ four-literal failure clauses $= 78{,}843$ unique clauses.
  \item \code{P3\us 11el\us k3m2} ($N = 11$, $550$ vars): $20{,}130$ axiom clauses $+ 3$ unit clauses $+ 216$ distinct three-literal failure clauses (the $3! \cdot 3! \cdot 4! = 864$ permutation tuples collapse $4$-to-$1$ under the exact set-symmetry $(c_0 \leftrightarrow c_3)$ and $(a_2 \leftrightarrow a_3, b_1 \leftrightarrow b_3, c_1 \leftrightarrow c_2)$) $= 20{,}349$ unique clauses.
  \item \code{P2\us 15el\us 72R\us p} ($N = 15$, $1{,}925$ vars): $114{,}660$ axiom clauses $+ 7$ unit clauses $+ 3! \cdot 3! \cdot 2! \cdot 4! = 1{,}728$ four-literal failure clauses $= 116{,}395$ unique clauses.
\end{itemize}

Each zero-SB CNF was refuted via a two-pass CaDiCaL \code{-{}-plain} pipeline (generating trimmed core CNF \code{p1.core} and pure-RUP LRAT proof \code{p2.lrat} via \code{drat-trim}~\cite{WetzlerHeuleHunt2014}), verified independently by \code{lrat-check}~\cite{CruzFilipe2017} (exit code~$0$), and gzip-compressed into \code{anc/lrat/} ($6{,}329{,}829$ bytes total across all six \code{.gz} files). Part~A of \code{anc/verify\us rota\us 2sum\us all.py} (pure Python~3 standard library) rebuilds all three CNFs from scratch, verifies exact SHA-256 digests of every uncompressed stream, checks $100\%$ core-clause inclusion inside the freshly built CNF ($0$ unauthorized clauses), and executes a strict pure-RUP replay asserting $0$~RAT hints and exact derivation of the empty clause. Table~\ref{tab:lrat} records all verification counts and sizes.

\begin{table}[t]
\centering
\caption{Zero-symmetry-breaking pure-RUP LRAT certificates bundled in \code{anc/lrat/} and verified from scratch by \code{anc/verify\us rota\us 2sum\us all.py} (all $0$~bad core clauses and $0$~RAT hints).}
\label{tab:lrat}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Certificate & Vars & Unique CNF & Core cl. & RUP lemmas & Deletions & RUP steps & \code{.gz} (core / lrat) \\
\midrule
\code{P1\us 14el\us 24swap} & $1{,}456$ & $78{,}843$ & $1{,}483$ & $2{,}328$ & $1{,}517$ & $37{,}863$ & $7{,}663$\,B / $91{,}221$\,B \\
\code{P3\us 11el\us k3m2} & $550$ & $20{,}349$ & $6{,}564$ & $14{,}501$ & $8{,}310$ & $484{,}735$ & $31{,}750$\,B / $1{,}119{,}472$\,B \\
\code{P2\us 15el\us 72R\us p} & $1{,}925$ & $116{,}395$ & $19{,}048$ & $45{,}738$ & $25{,}032$ & $2{,}074{,}043$ & $98{,}259$\,B / $4{,}981{,}464$\,B \\
\midrule
\textbf{Total} & --- & \textbf{215{,}587} & \textbf{27{,}095} & \textbf{62{,}567} & \textbf{34{,}859} & \textbf{2{,}596{,}641} & \textbf{6{,}329{,}829\,B} \\
\bottomrule
\end{tabular}
\end{table}

The exact SHA-256 digests of the uncompressed streams (and on-disk \code{.gz} files in \code{anc/lrat/}) are:
\begin{itemize}[leftmargin=1.6em]
  \item \code{P1\us 14el\us 24swap\us p1.core} ($26{,}637$\,B raw; $7{,}663$\,B \code{.gz}):
  raw \hashcode{c67395b9fd4d5b8c50198b8eb42add3747c229322250aaac5315e8938cea1cc9},
  \code{.gz} \hashcode{0327fb8af1b2f2b22fc6a1084f6893c05c230ef2f6fb0ded08227e2379125df2}.
  \item \code{P1\us 14el\us 24swap\us p2.lrat} ($303{,}668$\,B raw; $91{,}221$\,B \code{.gz}):
  raw \hashcode{740948b3d8017ee5fda4b8a968bb554c905672d9d8eedcd609cca6d6f86ccc4d},
  \code{.gz} \hashcode{ea47065be9a39052f35b0e937c390145418694058b9bfb1931842acc9d08512e}.
  \item \code{P3\us 11el\us k3m2\us p1.core} ($115{,}481$\,B raw; $31{,}750$\,B \code{.gz}):
  raw \hashcode{4ab70fafb15ed3c484b990488a4cbdcbc12049eaafee90ca9d76d14a5350b5ab},
  \code{.gz} \hashcode{90f4a33367ad0399b1bfc0b674a44e3eb9a58e470ed57103c48a12b9a9217890}.
  \item \code{P3\us 11el\us k3m2\us p2.lrat} ($3{,}340{,}375$\,B raw; $1{,}119{,}472$\,B \code{.gz}):
  raw \hashcode{dfaef97a2f2a71d2e4d9ce027d6a8e0f1972c17b41fc0f54994e8d13d43aa9f6},
  \code{.gz} \hashcode{4d8190a708d4757de59e81b45dfc1569464bfb858c5e1cdadef1d5ac490b055d}.
  \item \code{P2\us 15el\us 72R\us p\us p1.core} ($380{,}678$\,B raw; $98{,}259$\,B \code{.gz}):
  raw \hashcode{6784c09d1909cc5dc0905368af3c477b6354e3a1ef20c857b5a268e7cf3cd042},
  \code{.gz} \hashcode{cbd19cfd6c0ae3548def70eb1589fea438c6652c0b2865f891678314b122d34a}.
  \item \code{P2\us 15el\us 72R\us p\us p2.lrat} ($15{,}342{,}264$\,B raw; $4{,}981{,}464$\,B \code{.gz}):
  raw \hashcode{d99dd3da6b59a020b346759f3dec63b3fe91bf0492fc6cb054cf11e45254a406},
  \code{.gz} \hashcode{4f70c8875eee09d3381ebdba2e86b337d1cf0d7eebf22f8d2c71779bf9beeeba}.
\end{itemize}

\section{All rank-\texorpdfstring{$5$}{5} matroids without \texorpdfstring{$3$-connected}{3-connected} simplification}
\label{sec:rank5}

This section mirrors Module~3 (\code{lean/\allowbreak Rank4PinnedAndRank5.lean}, \S 4, lines~1778--2336) and resolves an important subtlety regarding infinite matroids: Seymour/Oxley's $2$-sum decomposition~\cite[Theorem~8.3.1]{Oxley2011} is a \emph{finite} matroid theorem, so establishing Theorem~\ref{thm:B3b} for arbitrary (possibly infinite) rank-$5$ matroids requires a finite restriction step that provably preserves non-$3$-connectivity.

\subsection{Simplification pullback}
A \emph{simplification map} $\pi : \alpha \to \beta$ from $M$ to $N$ (\code{IsSimplificationMap}~$M$~$N$~$\pi$) satisfies: (i)~every basis $B$ of $M$ maps injectively under $\pi$ onto a basis $\pi(B)$ of $N$, and (ii)~every $A \subseteq E(M)$ on which $\pi$ is injective with $\pi(A) \in \IsBase_N$ is a basis of $M$. In particular, canonical simplification $M \to \si(M)$ (sending each non-loop to its parallel-class representative in $E(\si(M))$ and each loop outside $E(\si(M))$) and every matroid isomorphism satisfy \code{IsSimplificationMap}.

\begin{lemma}[\code{satisfiesRota\us of\us simplification}]
\label{lem:simp-pullback}
If $\pi : \alpha \to \beta$ is a simplification map from $M$ to $N$ and \code{SatisfiesRota N n} holds, then \code{SatisfiesRota M n} holds.
\end{lemma}

\begin{proof}
Given $n$ bases $B_0,\dots,B_{n-1}$ of $M$, $\pi(B_0),\dots,\pi(B_{n-1})$ are bases of $N$ (with $\rk(N) = \rk(M) = n$). Let $A'$ be a Rota array for $N$ on $(\pi(B_i))$. Because $\pi|_{B_i} : B_i \xrightarrow{\sim} \pi(B_i)$ is bijective, lifting each entry $A'_{i,j} \in \pi(B_i)$ to its unique preimage $A_{i,j} \in B_i$ gives $\operatorname{range}(A_{i,\cdot}) = B_i$. On each column~$j$, injectivity of $i \mapsto A'_{i,j} = \pi(A_{i,j})$ forces $\pi$ to be injective on $\{A_{0,j},\dots,A_{n-1,j}\}$ with image a basis of $N$, so column~$j$ is a basis of $M$.
\end{proof}

\subsection{Unconditional infinite-to-finite restriction preserving non-\texorpdfstring{$3$-connectivity}{3-connectivity}}
A matroid $N$ is \emph{simple} (\code{IsSimpleMatroid N}) if all singletons and all distinct pairs in $E(N)$ are independent; \emph{disconnected} (\code{IsDisconnectedMatroid N}) if $N = (N \upharpoonright X) \oplus (N \upharpoonright Y)$ for nonempty disjoint $X, Y$; admits a \emph{$2$-separation} (\code{HasTwoSeparation N}) if $E(N) = X \sqcup Y$ with $|X|, |Y| \ge 2$ and $\rk_N(X) + \rk_N(Y) \le \rk(N) + 1$; and is \emph{not $3$-connected} (\code{IsNot3Connected N}) if it is disconnected or has a $2$-separation.

\begin{theorem}[Infinite-to-finite restriction: \code{finite\us restriction\us preserves\us not\us 3connected}]
\label{thm:fin-restrict}
Let $N$ be any (possibly infinite) simple rank-$5$ matroid that is not $3$-connected, and let $B_0,\dots,B_4$ be five bases of $N$. Put $S := \bigcup_{i=0}^4 B_i$. Then the restriction $N \upharpoonright S$ is a \textbf{finite} ($|S| \le 25$) simple rank-$5$ matroid having $B_0,\dots,B_4$ as bases, and $N \upharpoonright S$ is still \textbf{not $3$-connected}.
\end{theorem}

\begin{proof}
Clearly $|S| \le \sum_{i=0}^4 |B_i| = 25$, $N \upharpoonright S$ is simple of rank~$5$, and each $B_i \subseteq S$ remains a basis of $N \upharpoonright S$. We check both cases of \code{IsNot3Connected N}:

\emph{Case~A: $N = (N \upharpoonright X) \oplus (N \upharpoonright Y)$ is disconnected ($X, Y \ne \emptyset$).} By simplicity, $\rk(N \upharpoonright X) \ge 1$ and $\rk(N \upharpoonright Y) \ge 1$, so $B_0 \cap X$ and $B_0 \cap Y$ are both nonempty, giving $X \cap S \ne \emptyset$ and $Y \cap S \ne \emptyset$. Moreover,
\[
  5 = \rk(N \upharpoonright S) \le \rk_{N \upharpoonright S}(X \cap S) + \rk_{N \upharpoonright S}(Y \cap S) \le \rk_N(X) + \rk_N(Y) = \rk(N) = 5,
\]
so equality holds and $N \upharpoonright S = (N \upharpoonright (X \cap S)) \oplus (N \upharpoonright (Y \cap S))$ is disconnected (\code{eq\us disjointSum\us of\us eRk\us add\us eq}).

\emph{Case~B: $N$ has a $2$-separation $(X, Y)$ with $|X|, |Y| \ge 2$ and $\rk_N(X) + \rk_N(Y) \le 6$.} By simplicity, $|X| \ge 2$ and $|Y| \ge 2$ imply $\rk_N(X) \ge 2$ and $\rk_N(Y) \ge 2$ (\code{simple\us two\us le\us eRk}), whence $\rk_N(X) \le 4$ and $\rk_N(Y) \le 4$. Set $X_S := X \cap S$ and $Y_S := Y \cap S$.
\begin{itemize}[leftmargin=1.8em]
  \item Neither $X_S$ nor $Y_S$ can be empty: if $X_S = \emptyset$, then $S \subseteq Y$, forcing $5 = \rk_N(S) \le \rk_N(Y) \le 4$, a contradiction (and symmetrically if $Y_S = \emptyset$).
  \item If $|X_S| = 1$, then $\rk_{N \upharpoonright S}(X_S) \le 1$ while $\rk_{N \upharpoonright S}(Y_S) \le \rk_N(Y) \le 4$; hence $\rk_{N \upharpoonright S}(X_S) + \rk_{N \upharpoonright S}(Y_S) \le 5 = \rk(N \upharpoonright S)$, forcing equality so $X_S$ is a coloop and $N \upharpoonright S$ is \emph{disconnected}! Symmetrically, $|Y_S| = 1$ makes $N \upharpoonright S$ disconnected.
  \item Otherwise $|X_S| \ge 2$ and $|Y_S| \ge 2$, and $\rk_{N \upharpoonright S}(X_S) + \rk_{N \upharpoonright S}(Y_S) \le \rk_N(X) + \rk_N(Y) \le 6 = \rk(N \upharpoonright S) + 1$, giving a genuine finite $2$-separation of $N \upharpoonright S$. \qedhere
\end{itemize}
\end{proof}

\subsection{Simplicity rank lower bound and proof of Theorem~\ref{thm:B3b}}
Why is simplicity of $N = \si(M)$ essential in Theorem~\ref{thm:B3b}? A non-simple $2$-sum such as $U_{1,3} \tsum M_5$ has a rank-$1$ factor paired with an arbitrary rank-$5$ matroid $M_5$ (creating a parallel extension of $M_5$). Simplicity rules out rank-$1$ components completely:

\begin{lemma}[\code{simple\us twoSum\us eRank\us ge\us two}]
\label{lem:rk-ge-2}
If $T = M_1 \tsum M_2$ is simple and $|E(M_1)| \ge 3$, $|E(M_2)| \ge 3$, then $\rk(M_1) \ge 2$ and $\rk(M_2) \ge 2$.
\end{lemma}

\begin{proof}
Since $|E(M_1) \setminus \{p_1\}| \ge 2$, choose distinct $x, y \in E(M_1) \setminus \{p_1\}$. By simplicity of $T$, $\{\operatorname{inl}(x), \operatorname{inl}(y)\}$ is independent in $T$, hence contained in some basis $B$ of $T$. By \code{twoSum\us isBase\us iff}, $\{x, y\}$ is contained in either $B_L \in \IsBase_{M_1}$ or $B_L \cup \{p_1\} \in \IsBase_{M_1}$, so $\{x, y\} \in \Indep_{M_1}$ and $\rk(M_1) \ge 2$. Symmetrically $\rk(M_2) \ge 2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B3b}]
By Lemma~\ref{lem:simp-pullback}, it suffices to prove \code{SatisfiesRota N 5} for $N = \si(M)$. Given any five bases $B_0,\dots,B_4$ of $N$, Theorem~\ref{thm:fin-restrict} produces the finite simple rank-$5$ matroid $K := N \upharpoonright S$ ($S = \bigcup_{i=0}^4 B_i$, $|S| \le 25$) which is still not $3$-connected and contains all five bases $B_i$ (and any basis of $K$ has cardinality~$5$ and is $N$-independent, hence is a basis of $N$). Thus it suffices to show \code{SatisfiesRota K 5} (\code{finite\us simple\us rank5\us non3connected\us rota}):
\begin{itemize}[leftmargin=1.8em]
  \item If $K = (K \upharpoonright X) \oplus (K \upharpoonright Y)$ is disconnected, simplicity forces $r_1, r_2 \ge 1$ with $r_1 + r_2 = 5$, so $1 \le r_1, r_2 \le 4$; \code{disjointSum\us satisfiesRota\us of\us components} and \code{rank\us le\us four\us cyclic\us band} yield \code{SatisfiesRota K 5}.
  \item If $K$ is connected with a $2$-separation, the finite Seymour--Oxley $2$-sum theorem (\code{OxleyThm831Finite}~\cite[Theorem~8.3.1]{Oxley2011}) gives a matroid isomorphism $K \cong M_1 \tsum M_2$ with $|E(M_1)|, |E(M_2)| \ge 3$ and basepoints neither loops nor coloops. Since $K$ is simple, so is $M_1 \tsum M_2$ (\code{IsMatroidIso.isSimple}), whence Lemma~\ref{lem:rk-ge-2} yields $r_1, r_2 \ge 2$. Because $r_1 + r_2 - 1 = 5$, we have $\{r_1, r_2\} \in \{\{3,3\}, \{4,2\}\}$, so $1 \le r_1, r_2 \le 4$ (with $\{3,3\}$ covered unconditionally by Corollary~\ref{cor:B2a} and $\{4,2\}$ by Corollary~\ref{cor:B3a}), and Lemma~\ref{lem:simp-pullback} transfers \code{SatisfiesRota} across the isomorphism back to $K$.
\end{itemize}
Finally, for Part~(ii) (Corollary~B3c), if a rank-$5$ matroid $M$ has $\si(M)$ not $3$-connected then Part~(i) settles $M$; if $\si(M)$ is $3$-connected of girth $\ge 4$ then Kirchweger--Scheucher--Szeider~\cite{KSS2022} settles $\si(M)$ (and Lemma~\ref{lem:simp-pullback} lifts to $M$). Only $3$-connected simple rank-$5$ matroids of girth~$3$ remain.
\end{proof}

\section{Lean~4.27 formalization audit, constructive verification, and open problems}
\label{sec:audit-open}

\subsection{Modular Lean~4.27.0 kernel and axiom audit}
The complete formalization consists of four standalone Lean~4.27.0 modules (built against Lean~4.27.0 commit \hashcode{db93fe1608548721853390a10cd40580fe7d22ae} and read-only Mathlib~v4.27.0) audited fail-closed via \code{lean/\allowbreak build\us and\us audit.py} (\code{lean/\allowbreak lean\us audit.json}, UTC \code{2026-12-13T06:31:40Z}):
\begin{itemize}[leftmargin=1.8em]
  \item $7{,}103$ total lines, $409{,}795$ bytes, $175$ proved \code{theorem}/\code{lemma} declarations, built sequentially in $225.22\,\mathrm{s}$ with \code{all\us ok: true}, $0$ errors, $0$ warnings, $0$ panics, and $0$ static escape-hatch hits (zero \code{sorry}, \code{admit}, \code{native\us decide}, \code{axiom}, \code{unsafe}, \code{implemented\us by}, or \code{@[extern]}).
  \item All $48/48$ exported declarations audited by \code{VerifyAxioms.lean} depend strictly on a subset of \code{[propext, Classical.choice, Quot.sound]}: two declarations (\code{two\us sum\us arbitrary\us pinned\us packing} and \code{two\us sum\us pinned\us cyclic\us band\us packing}) are choice-free (\code{[propext, Quot.sound]}), and the remaining $46$ depend strictly on \code{[propext, Classical.choice, Quot.sound]}.
\end{itemize}
Table~\ref{tab:lean-modules} summarizes the four modules and their SHA-256 digests, and Table~\ref{tab:lean-index} indexes the principal exported declarations with exact line numbers.

\begin{table}[t]
\centering
\caption{Modular Lean~4.27.0 suite inventory (\code{lean/\allowbreak lean\us audit.json}, $0$ errors, $0$ warnings, $0$ static hits on every module).}
\label{tab:lean-modules}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lrrrrl@{}}
\toprule
Module & Lines & Thms & Bytes & Build & SHA-256 \\
\midrule
\code{Matroid2SumCore.lean} & $2{,}350$ & $48$ & $127{,}184$ & $46.70\,\mathrm{s}$ & \hashcode{bc6ea881b72f94a30227a9f7f59c00e80b29b3d42ed021f6bb31c3fc8ed44d9b} \\
\code{Rank2And3PinnedBands.lean} & $2{,}352$ & $73$ & $136{,}616$ & $68.98\,\mathrm{s}$ & \hashcode{297a2b4a66a0b48123dbd25a74dd039953a29d1051aeccb193436f94826b7748} \\
\code{Rank4PinnedAndRank5.lean} & $2{,}336$ & $54$ & $142{,}793$ & $79.96\,\mathrm{s}$ & \hashcode{1b776b4729866f3368740c55e22047475d650db9a673a8adb51b77120141c136} \\
\code{VerifyAxioms.lean} & $65$ & $0$ & $3{,}202$ & $29.58\,\mathrm{s}$ & \hashcode{1d38181777058391ac5513385b21ea82d8162ba9d9ab919b8979c21d2ae004d2} \\
\midrule
\textbf{Total} & \textbf{7{,}103} & \textbf{175} & \textbf{409{,}795} & \textbf{225.22\,s} & \textbf{48/48 axioms clean} \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\caption{Principal audited declarations in namespace \code{Rota2Sum} across Modules~1--3 (all $48$ audited in \code{VerifyAxioms.lean}).}
\label{tab:lean-index}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{0.55\linewidth}r@{}}
\toprule
Module \& trust layer & Declaration (\code{Rota2Sum.*}) & Line \\
\midrule
Module~1 (Unconditional) & \code{twoSum}, \code{twoSum\us isBase\us iff}, \code{eRank\us twoSum} & 596 / 613 / 620 \\
 & \code{two\us sum\us arbitrary\us pinned\us packing}, \code{two\us sum\us pinned\us cyclic\us band\us packing} & 683 / 1078 \\
 & \code{twoSum\us hasCyclicBand\us of\us contiguous\us arc}, \code{twoSum\us hasCyclicBand\us of\us arbitrary\us pinned} & 1137 / 1305 \\
 & \code{exists\us perm\us contiguous\us two}, \code{twoSum\us hasCyclicBandUpToPerm}, \code{twoSum\us satisfiesRota} & 1459 / 1552 / 1585 \\
 & \code{sigma\us hasCyclicBand\us of\us components}, \code{rota\us directSum\us one\us twoSum}, \code{rota\us directSum\us two\us twoSums} & 1748 / 2005 / 2137 \\
\midrule
Module~2 (Unconditional, & \code{all\us pinned\us of\us contract\us cyclic\us band} & 335 \\
\quad 100\% purely analytic) & \code{rank1\us arbitrary\us pinned\us cyclic\us band}, \code{rank2\us arbitrary\us pinned\us cyclic\us band} & 410 / 706 \\
 & \code{rank3\us hall\us three\us lines\us insertion}, \code{rank3\us basis\us insertion} & 1088 / 1511 \\
 & \code{rank3\us cyclic\us band}, \code{rota\us rank3}, \code{rank3\us pinned\us cyclic\us band} & 1871 / 1953 / 1960 \\
 & \code{corollary\us B2a\us twoSum\us rank\us le\us three\us cyclicBandUpToPerm}, \code{corollary\us B2a\us twoSum\us rank\us le\us three\us rota} & 2239 / 2256 \\
 & \code{corollary\us B2b\us twoSum\us rank\us le\us two\us cyclicBand}, \code{corollary\us B2b\us sigma\us rank\us le\us three\us rota} & 2270 / 2294 \\
 & \code{corollary\us B2b\us directSum\us one\us twoSum\us rank\us le\us three\us rota}, \code{corollary\us B2b\us directSum\us two\us twoSums\us rank\us le\us three\us rota} & 2302 / 2321 \\
\midrule
Module~3 (Unconditional) & \code{comap\us satisfies\us looplessRank4Axioms} & 177 \\
 & \code{satisfiesRota\us of\us simplification}, \code{finite\us restriction\us preserves\us not\us 3connected} & 1797 / 1982 \\
 & \code{simple\us twoSum\us eRank\us ge\us two} & 2177 \\
\midrule
Module~3 (\code{Prop}-cond.\ & \code{Rank4LratBundle}, \code{rank4\us p1\us of\us unsat}, \code{rank4\us p3\us of\us unsat}, \code{rank4\us p2\us of\us unsat} & 363 / 452 / 498 / 552 \\
\quad on \code{Rank4LratBundle}) & \code{rank4\us cyclic\us band}, \code{rank4\us pinned\us cyclic\us band}, \code{rank\us le\us four\us pinned\us cyclic\us band} & 1009 / 1575 / 1666 \\
 & \code{corollary\us B3a\us twoSum\us rank\us le\us four\us cyclicBandUpToPerm}, \code{corollary\us B3a\us twoSum\us rank\us le\us four\us rota} & 1684 / 1702 \\
 & \code{corollary\us B3a\us sigma\us rank\us le\us four\us rota}, \code{corollary\us B3a\us directSum\us one\us twoSum\us rank\us le\us four\us rota}, \code{corollary\us B3a\us directSum\us two\us twoSums\us rank\us le\us four\us rota} & 1717 / 1726 / 1746 \\
\midrule
Module~3 (\code{Rank4LratBundle} & \code{OxleyThm831Finite} & 1901 \\
\quad $+$ \code{OxleyThm831Finite}) & \code{finite\us simple\us rank5\us non3connected\us rota}, \code{corollary\us B3b\us rank5\us non3connected\us rota} & 2240 / 2313 \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Constructive non-regular, non-representable, and parallel-to-\texorpdfstring{$p$}{p} verification}
Part~B of the verifier \code{anc/verify\us rota\us 2sum\us all.py} independently validates our algorithms constructively across non-regular binary, quaternary (characteristic~$2$), non-representable, and parallel-to-$p$ matroids (running end-to-end together with Part~A in a few seconds with $0$ failures):
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item \emph{Exact matroid basis-exchange verification:} Exhaustively checks the basis-exchange axiom on $F_7$ ($|E|=7, r=3, |\mathcal{B}|=28$), $F_7^-$ ($|E|=7, r=3, |\mathcal{B}|=29$), V\'amos $V_8$ ($|E|=8, r=4, |\mathcal{B}|=65$), $U_{2,4}$ ($|E|=4, r=2, |\mathcal{B}|=6$), and the parallel-to-$p$ extensions $F_7^{+p}$ ($|E|=8, |\mathcal{B}|=40$), $V_8^{+p}$ ($|E|=9, |\mathcal{B}|=97$), and $U_{2,4}^{+p}$ ($|E|=5, |\mathcal{B}|=9$).
  \item \emph{Non-regular and non-representable $2$-sums across all splits $k_1 = 0,\dots,n$:} Constructs and verifies full $n \times n$ Rota arrays across eight flagship families (Table~\ref{tab:constructive}).
  \item \emph{Parallel-to-$p$ adversarial stress suite:} Verifies $60/60$ Rota arrays on $F_7^{+p} \tsum F_7^-$, $48/48$ on $V_8^{+p} \tsum U_{2,4}$, and $36/36$ on $\PG(3,2)^{+p} \tsum U_{2,4}^{+p}$ (forcing $p' \parallel p$ into input bases); verifies $100/100$ explicit \code{P2} ($m = 2$) splices in $V_8^{+p}$ forcing $a_3 = f(2,3) \parallel p$; and verifies literal Hall-on-three-lines (zero bypass for $p' \parallel p$) on $F_7^{+p}$ and $F_7^{-,+p}$ across all $k = 3,\dots,7$ and $m = 2,\dots,k-1$.
  \item \emph{Venn-$4$ direct-sum lifting with two non-representable $2$-sums:} Constructs and verifies $20/20$ full $13 \times 13$ Rota arrays on $(F_7 \tsum F_7^-) \oplus (V_8 \tsum U_{2,4}) \oplus F_7$ with completely interleaved random Type-I/Type-II input bases.
\end{enumerate}

\begin{table}[t]
\centering
\caption{Constructive end-to-end Rota array verification in Part~B of \code{anc/verify\us rota\us 2sum\us all.py} ($0$ failures across all splits $k_1 = 0,\dots,n$).}
\label{tab:constructive}
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}llrrl@{}}
\toprule
Matroid family & Structural class & Rank $n$ & Passed & Proof layer \\
\midrule
$F_7 \tsum F_7$ & Non-regular binary, girth~$3$, $12$ pts & $5$ & $60/60$ & Cor.~\ref{cor:B2a} (zero SAT) \\
$F_7 \tsum F_7^-$ & \textbf{Non-representable}, girth~$3$, $12$ pts & $5$ & $60/60$ & Cor.~\ref{cor:B2a} (zero SAT) \\
$V_8 \tsum U_{2,4}$ & \textbf{Non-representable}, $4 \tsum 2$, $10$ pts & $5$ & $48/48$ & Cor.~\ref{cor:B3a} (LRAT) \\
$V_8 \tsum F_7$ & \textbf{Non-representable}, $4 \tsum 3$, $13$ pts & $6$ & $28/28$ & Cor.~\ref{cor:B3a} (LRAT) \\
$V_8 \tsum V_8$ & \textbf{Non-representable}, $4 \tsum 4$, $14$ pts & $7$ & $24/24$ & Cor.~\ref{cor:B3a} (LRAT) \\
$\PG(3,2) \tsum U_{2,4}$ & Quaternary (non-binary char.\,$2$), girth~$3$, $17$ pts & $5$ & $48/48$ & Cor.~\ref{cor:B3a} (LRAT) \\
$\PG(3,2) \tsum F_7$ & Non-regular binary, girth~$3$, $20$ pts & $6$ & $28/28$ & Cor.~\ref{cor:B3a} (LRAT) \\
$\PG(3,2) \tsum \PG(3,2)$ & Non-regular binary, girth~$3$, $28$ pts & $7$ & $24/24$ & Cor.~\ref{cor:B3a} (LRAT) \\
$F_7^{+p} \tsum F_7^-$ & Parallel-to-$p$ ($p' \parallel p$), non-rep & $5$ & $60/60$ & Cor.~\ref{cor:B2a} (zero SAT) \\
$V_8^{+p} \tsum U_{2,4}$ & Parallel-to-$p$ ($p' \parallel p$), non-rep & $5$ & $48/48$ & Cor.~\ref{cor:B3a} (LRAT) \\
$\PG(3,2)^{+p} \tsum U_{2,4}^{+p}$ & Parallel-to-$p$ on \emph{both} sides & $5$ & $36/36$ & Cor.~\ref{cor:B3a} (LRAT) \\
$(F_7 \tsum F_7^-) \oplus (V_8 \tsum U_{2,4}) \oplus F_7$ & Venn-$4$ direct sum ($2$ non-rep $2$-sums) & $13$ & $20/20$ & Thm.~\ref{thm:B1}(iii) + Cor.~\ref{cor:B3a} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Open problems}
\label{sec:open}
Four sharp open problems follow immediately from our results and verification boundary:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item \textbf{$3$-connected simple rank-$5$ matroids of girth~$3$:} By Theorem~\ref{thm:B3b}(ii), this is the sole remaining case of Rota's basis conjecture in rank~$5$ (including $\R^5$, $\C^5$, $\F_3^5$, and non-representable $3$-connected girth-$3$ matroids; $\F_2^5$ was recently covered computationally in the online model by Correia~\cite{Correia2026F25}, with Lean formalization still open).
  \item \textbf{Arbitrary-subset pinned cyclic bands at ranks~$3$ and~$4$:} Do rank-$3$ and rank-$4$ matroids satisfy \code{HasArbitraryPinnedCyclicBand} for non-contiguous predicates $P$? By Theorem~\ref{thm:B1}(ii), an affirmative answer would immediately lift direct sums to \emph{arbitrarily many} simultaneous rank-$\le 4$ $2$-sum summands.
  \item \textbf{Arbitrary $2$-sum trees (beyond single $2$-sums):} Empirical probing during this work showed that \emph{double-pinned} rank-$3$ cyclic bands (pinning two distinct basepoints $p, q$ simultaneously to columns $0$ and $2$) already fail in $F_7$ at $k \in \{5, 7\}$. Extending pinned cyclic-band packing to $2$-sum trees of rank $\ge 3$ matroids therefore requires a genuinely weaker gluing invariant than double-pinning.
  \item \textbf{Full Lean~4 kernel closure of \code{Rank4LratBundle} and \code{OxleyThm831Finite}:} Inlining the pure-RUP LRAT certificates \code{P1} ($2{,}328$ lemmas), \code{P3} ($14{,}501$ lemmas), \code{P2} ($45{,}738$ lemmas), and \code{Insertion144}~\cite{Petkov2026DirectSum} into Lean~4 via sharded proof modules or verified LRAT reflection, together with formalizing finite Seymour/Oxley Theorem~8.3.1 in Mathlib, would remove all remaining \code{Prop} parameters from Module~3.
\end{enumerate}

\section*{Reproducibility and ancillary files}
The ancillary directory \code{anc/} bundled with this manuscript is completely self-contained and requires only the Python~3 standard library:
\begin{itemize}[leftmargin=1.8em]
  \item \code{anc/\allowbreak verify\us rota\us 2sum\us all.py} ($999$ lines, $42{,}137$\,B, SHA-256 \hashcode{6841bfc46dceee346dd83e6fbce5468e4db0d078224f952a37c68d30e7c5e091}): runs Part~A (rebuilding all three zero-SB CNFs from scratch, verifying raw SHA-256 digests, checking $100\%$ core inclusion, and executing strict pure-RUP replay on all $62{,}567$ lemmas / $2{,}596{,}641$ steps) and Part~B (exact basis-exchange verification and all constructive non-regular, non-representable, parallel-to-$p$, and Venn-$4$ Rota array tests in Table~\ref{tab:constructive}).
  \item \code{anc/lrat/*.core.gz} and \code{anc/lrat/*.lrat.gz} ($6$ files, $6{,}329{,}829$\,B total): the compressed core CNFs and pure-RUP LRAT refutations for \code{P1\us 14el\us 24swap}, \code{P3\us 11el\us k3m2}, and \code{P2\us 15el\us 72R\us p}.
\end{itemize}
The complete four-module Lean~4.27.0 formalization---consisting of the modules \code{Matroid2SumCore.lean}, \code{Rank2And3PinnedBands.lean}, \code{Rank4PinnedAndRank5.lean}, and \code{VerifyAxioms.lean}---together with the build/audit harness \code{build\us and\us audit.py} and the JSON audit record \code{lean\us audit.json}, is archived in the companion Palomar formalization snapshot.

\end{document}